\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{lmodern}
\usepackage[final]{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr,array}
\definecolor{ink}{HTML}{142F4B}
\definecolor{sea}{HTML}{036763}
\definecolor{rust}{HTML}{913E0A}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfauthor={Mo Li and Ziwei Hong},pdftitle={All-pairs linear communication on graphs of growing degree}]{hyperref}
\newtheoremstyle{main}{7pt}{7pt}{\itshape}{}{\color{ink}\bfseries}{.}{.5em}{}
\theoremstyle{main}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\subhead}[1]{\par\medskip\noindent{\color{sea}\bfseries #1}\quad}
\begin{document}
\noindent{\small\color{sea}\bfseries NETWORK CODING\hfill TOTAL VOLUME\enspace/\enspace EDGE LOAD}\par
\vspace{3mm}\noindent
{\fontsize{23}{26}\selectfont\bfseries\color{ink}All-pairs linear communication\\[2pt]on graphs of growing degree\par}
\vspace{2mm}
\noindent{\color{sea}\sffamily Mo Li and Ziwei Hong\quad{\small\color{ink}AI collaboration with ChatGPT (OpenAI)}}\par
\noindent{\color{sea}\rule{\linewidth}{.9pt}}
\begin{abstract}
On a graph with $n$ terminals, arbitrary relays and maximum degree $D$, linear exchange
requires $\Omega(\sqrt{1+\log n/\log(2D)})$ scalar transmissions per
demand symbol over every field. A stronger lower bound charges each
endpoint by the square root of the logarithm of its neighbour's position
in a local ordering. It holds even for the Zariski closure of the
signed matrix comparison for local linear equations. The proof
transports first moments in flag spaces by a variable shift on each
wire, then uses a supporting hyperplane to convert a pair-entropy
inequality into a placement. For designed graphs we determine the
power of the logarithm in the volume and in the number of vertices
needed to attain the exact minimum peak. A tight case is equivalent to
the existence of a finite projective plane. We also give bounds for
independent demands with unequal terminal weights.
\end{abstract}

\section{Statements and scope}
All logarithms are binary. A finite graph has $n\ge2$ distinct terminals
and any number of other vertices. For each ordered pair $(i,j)$ of
terminals, $i$ holds $b\ge1$ independent field elements required at $j$.
Include the local pairs as free deliveries. Each use of a link sends one
scalar. The list $\mathcal W$ of uses is fixed in advance and has length
$W$. Both directions count. Parallel uses of the same link count
separately. We omit local self-copies. Put $q=W/(n^2b)$.

Each scalar sent is a fixed linear combination of local inputs and
received scalars, with arbitrary storage and reuse. In the causal model
only earlier arrivals are allowed. In the feedback model the simultaneous
system must have a unique solution for every input. Decoding is linear.
The results also allow the larger local equation and border models
defined in Sections~\ref{sec:seed} and~\ref{sec:border}.

At each vertex $v$ order its distinct neighbours arbitrarily, starting at
one. Let $r_v(u)$ be the position of $u$ and $w_{v,r}$ the number of uses
of the link at position $r$, summed over its two directions.
The cheapest ordering puts the busiest links first.

\begin{theorem}[Ordered neighbours]\label{thm:main}
There is an absolute $c>0$ such that for $n\ge3$ every linear exchange satisfies
\begin{equation}\label{eq:main}
 \boxed{\displaystyle
 \sum_v\sum_{r=2}^{\deg v}w_{v,r}\sqrt{\log\min\{r,n\}}
 \ \ge\ c\,n^2b\sqrt{\log n}.}
\end{equation}
The same holds whenever $P_{\mathcal W}\succeq P_{\mathcal D}$ for
the all-pairs list $\mathcal D$. No constant depends on the field.
\end{theorem}

\begin{corollary}[Entropy and maximum degree]\label{cor:goal}
Choose a uniformly random send and order its endpoints $X,Y$ by a fair
coin, giving law $\alpha$. Write $H=H_\alpha(Y\mid X)$. For $n\ge3$,
\[
 q\min\{H,\sqrt H\}\gtrsim\sqrt{\log n}.
\]
For all $n\ge2$ and support degree at most $D\ge1$,
\[
 q\ \gtrsim\ \sqrt{1+\frac{\log n}{1+H}}
 \ \ge\ \sqrt{1+\frac{\log n}{\log(2D)}} .
\]
\end{corollary}
\newpage\begin{proof}
In decreasing order of traffic, the conditional probability at position
$r$ is at most $1/r$. Divide \eqref{eq:main} by $2W$. The mean charge is at
most $\sqrt H$ by Jensen, and at most $H$ since $\sqrt{\log r}\le\log r$
at $r\ge2$. The cut bound $q\ge1-1/n$ proved below gives the second
statement, including $n=2$. For two terminals with one edge, $H=0$,
so the first statement needs its size restriction.
\end{proof}

\subhead{An example separating the bounds.}
Take even $n$, with $n/2$ terminal leaves at each of two centres joined
by a path of length $s=\lceil\sqrt{\log n}\rceil$. Route along the tree.
Cuts certify optimal volume
$W=2n(n-1)b+s n^2b/2$. Internal path vertices have one bit of neighbour
entropy, leaves have zero, and the centres have entropy
$\Theta(\log n)$ with combined endpoint mass $\Theta(1/s)$.
The degree bound gives a constant, the entropy bound gives
$\Omega((\log n)^{1/4})$, and the mean ordered charge is $\Theta(1)$,
so \eqref{eq:main} gives the correct $\Omega(\sqrt{\log n})$.
Indeed path charges are at most one, and the centres have conditional
mean charge $\Theta(\sqrt{\log n})$.

\subhead{Robustness.}
The cap in \eqref{eq:main} is useful if a list has $W_0$ uses on a
support of degree $D$ and $W_1$ further uses at arbitrary endpoints.
Order the first support before the other links at every vertex. Then
$W_0\sqrt{\log(2D)}+W_1\sqrt{\log n}\gtrsim n^2 b\sqrt{\log n}$.
Thus a sufficiently small absolute multiple of $n^2b$ unrestricted
uses leaves the growing-degree bound on $W_0$ intact.

\subhead{Models and fields.}
Local certificates allow arbitrary internal witnesses as long as the
external relation is exact. By Lemma~\ref{lem:divergence} these give
constant matrix factorizations of the demand pencil through the wire
pencil. We allow Zariski closure over an algebraic closure of the field.
It suffices to work over the countable algebraic closure $K$ of its
prime field. Indeed a $K$-polynomial vanishing on all factorizations
over $K$ vanishes identically after substitution of indeterminate
multipliers, since $K$ is infinite. It therefore vanishes on all such
factorizations over any extension. Both pencils have prime-field
coefficients. This proves descent of the comparison itself.

For a nonzero finite abelian group with additive operations, choose a
prime dividing the order. In a causal or uniquely solvable feedback
protocol, restriction to the subgroup killed by this prime preserves
all endomorphisms and unique solvability. The homogeneous system remains
injective, hence bijective on the finite restricted group. In a basis
of this nonzero prime-field space, input lengths and transmission counts
scale by the same dimension. This gives Theorem~\ref{thm:main} and
Corollary~\ref{cor:goal} for those protocols as well.

\subhead{Consequences for designed networks.}
Let $3\le D\le n-1$, $R=1+\log n/\log D$. Theorem~\ref{thm:cores}
matches the power $1/2$ up to an arbitrary exponent loss with no
relays. For a budget of $M$ vertices in total, let $L^*(M)$ be the
optimal peak number of uses of an undirected edge. For every fixed
$\theta>1/2$, Theorem~\ref{thm:relaybudget} gives
\[
 \max\{1,n\sqrt R/M\}\lesssim \frac{D L^*(M)}{nb}
 \lesssim_\theta \max\{1,nR^\theta/M\}.
\]
The least budget attaining $\lceil 2(n-1)b/D\rceil$ is
$nR^{1/2+o(1)}$ as $R\to\infty$. Routing requires $\Theta(nR)$ vertices.
At $n=D(D-1)+1$, attainment on $2n$ vertices is equivalent to a
projective plane of order $D-1$ (Corollary~\ref{thm:relayplane}).
The network-design role of projective planes is classical, for
example in the broadcast link model of \cite{Plane}. Here the
necessity of common neighbours follows from a decomposition at
saturated terminal cuts, even with interacting relays.

\subhead{Relation to previous work.}
The fixed-degree obstruction and the conversion from matrix ranks to
Hadamard spaces are due to Wang and Wu \cite{WW}. Their Theorem~2.1
treats a characteristic-two relaxation. Their Theorem~1.1 estimates a
geometric Poincar\'e constant. Nunley \cite[Section 11, Proposition 3]{Nunley}
gives $q\ge\sqrt{\log n}/(2^{116}\log(2D))$ for causal protocols
over every field, $n\ge4$. Both communication comparisons have the degree
logarithm outside the radical. The source notes \cite{Notes} also give
a fixed-degree argument using formal time. We need only a qualitative
fixed-degree obstruction to invoke \cite[Corollary 5.2]{Entropy}.
The steps from there are the cut for unequal powers, finite recentering,
metric transport, and the first-moment optimization below. The spectral
plane and rectangle theorems, pair-law inequality and fixed-prime
template are external mathematical inputs. No counting-complexity
hypothesis is assumed. The comparison is with the indicated versions.

\section{A class of flag spaces without ports}\label{sec:seed}

Fix a countable algebraically closed field $K$. We need flag spaces over
this \emph{same} field to test local linear maps. We give the field argument
for the construction of Wang and Wu \cite[Sections 3--5]{WW}. Only divergence
of a ratio at fixed degree is needed here. We start with a version of their
local-system reduction that also keeps track of the individual wires.

\subsection{A local system at a degeneration}

On a finite vertex set fix $\lambda_o=0$ at one vertex and take the other
$\lambda_v$ to be independent indeterminates. For a list $\mathcal L$ of
ordered pairs, put
\[
 P_{\mathcal L}=\operatorname{diag}(\lambda_u-\lambda_v:uv\in\mathcal L).
\]
For rectangular matrices of homogeneous linear forms write $P\succeq Q$
when $Q$ is in the Zariski closure, in coefficient space, of $UPV$ for
arbitrary compatible matrices $U,V$ over $K$. Reversing a wire
negates one entry and can be absorbed by a multiplier. The relation is transitive
and respects direct sums. Indeed one can fix the outer multipliers, or one
summand, and use continuity before taking the next closure.

\begin{lemma}[Selecting a local system]\label{lem:chart}
If $P_{\mathcal W}\succeq P_{\mathcal D}$, there is a fixed sublist of
$\mathcal W$, with some orientations possibly reversed, and a uniquely
solvable linear system over $K((t))$ using one scalar on each selected wire.
Each state is computed from local inputs, local states and incoming wires.
In addition to the sent scalars the only states needed are the local
outputs. With inputs and outputs indexed by the same demand list, at their
respective sources and destinations, the transfer is in
$I+t\operatorname{Mat}_{|\mathcal D|}(K[[t]])$.
\end{lemma}

\begin{proof}
We recall the algebraic curve argument for a point in the closure of a
polynomial image. Close the graph in the product of projective parameter
space and affine target space. Proper projection supplies a closed point
above the prescribed value. In an affine neighborhood of this point in the
irreducible graph closure, take a finite Noether normalization to affine
$d$-space. The complement of the original graph has image in a proper
closed subset. For $d>0$ pull back a line through the image of the point
that is not contained in this subset. A component through the point has
dimension at least one by the height theorem for the $d-1$ equations, and
at most one by finiteness. It dominates the line, so its generic point lies
in the original graph. Normalize this curve and complete at a point over
the chosen point. The resulting discrete valuation ring is $K[[t]]$ since
the residue field is $K$. This gives Laurent series parameters with
regular image taking the prescribed value at zero. A zero-dimensional
graph needs only constant parameters.

Let $H=K^{|\mathcal D|}$. Stack the coordinate projections onto demands
starting at $v$ to form $S:H\to\bigoplus_v H$, and those ending at $v$ to
form $T$. Write $J$ for summation of the vertex blocks, so $JS=JT=I$.
By the curve argument and coefficient comparison,
\[
 BQ=S-T+O(t),\qquad B_{ve}=\epsilon_{ve}p_e,\qquad JB=0 .
\]
Here $p_e$ is the column of the left multiplier at wire $e$, $Q$ is the
right multiplier, and $\epsilon_{ve}$ is tail incidence minus head
incidence. The missing block at $o$ follows by summing. The notation
$O(t)$ means entrywise membership in $tK[[t]]$.

Select columns $B_I$ forming a basis of the image over $K((t))$. Then
$U=[B_I\ T]$ has full column rank. Choose a row selector $D$ minimizing
the valuation of a nonzero maximal minor $\det(DU)$. Each entry of
$U(DU)^{-1}$ is integral by the row replacement formula for determinants.
Thus $\Pi=U(DU)^{-1}D$ is an integral projection fixing $BQ+T$, and
$\Pi S=S+O(t)$. Solve
\[
 D[B_I\ T]\binom{z}{y}=DSx .
\]
The output is $y=J\Pi Sx$. Expand the determinant by vertex row blocks. Some term partitions
the columns into groups with every corresponding local minor nonsingular.
Each output is grouped at its destination and each selected wire at one
of its two endpoints. Assign it to that sender. Invert each local block
to express the outputs and sends there in terms of local inputs and
received wires. All dependencies are solved simultaneously.
No connectivity assumption entered the argument. Here and below,
if the graph carries holding arcs in the convention of \cite{Entropy},
each counts once towards its degree and has zero displacement.
\end{proof}

\subsection{The fixed-degree obstruction}

We use the width-uniform matrix estimate in \cite[Section 11, pp.~10--11]{Nunley},
based on \cite[Section 3.4]{WW} and the spectral estimates of \cite{FFT}.
We specify the numerical version since this is where field uniformity
matters. Let $a$ be invertible in $K$, $h=\log_2 a\ge10^6$. For a suitable
symmetric cyclic character table $H_a$ and every $k\ge1$,
$[I_a\mid H_a]\otimes I_k$ lies outside the Zariski closure of sums $R+N$
satisfying
\begin{equation}\label{eq:seed-block}
 \operatorname{rank}R\le 2^{-100}ak,\qquad
 \#\{\text{occupied }k\times k\text{ blocks per block row of }N\}
 \le 2^{\sqrt h/8}.
\end{equation}
The two bounds apply to separate summands.

Here is a check of the parameters in that estimate. For a matrix with
columns $m_{j\beta}$ indexed by block and position, assign the tensor
$\sum_{j,\beta}m_{j\beta}\otimes e_{j\beta}\otimes e_j$ to the sites
$x=(0,0)$, $u=(-1/2,z/2)$, $v=(-1/2,-z/2)$, where
\[
 z=\frac{16}{5\sqrt h},\qquad
 \Delta=\frac{\sqrt{1+z^2}+z}{2},\qquad R_0=1+z .
\]
Use the spectral value $\Phi$ with price $\Delta\log_2\Phi$ on this
triangle. The external inputs here are the spectral plane and rectangle
theorems of \cite[Theorems 2.1--2.2]{FFT}.
The order assumption supplies a primitive $a$th root and a nondegenerate
cyclic pairing. The two numerical conditions are
$\Delta/R_0\le 0.51$ and
$(2\Delta-R_0)h=(256/25)/(\sqrt{1+z^2}+1)\ge 5R_0$ since $z\le0.0032$.
To see the width-one bound, mirror the triangle across the vertical
axis and let $V_-,V_+$ denote the two spectral values for the list
$U=[I_a\mid H_a]$. Each is at most $2a$ by supplying the common
column label. Contract the two vector legs at $x$ using the ordinary
bilinear pairing. The Gram matrix $U^{\mathsf T}U$ has diagonal blocks
$I_a,aP$ with $P$ the negation permutation, and off-diagonal blocks
$H_a,H_a$. The two diagonal blocks together have rectangle value $2a$.
The off-diagonal blocks are a direct sum of two character-table
tensors, each of rectangle price $2\Delta h$ by \cite[Theorem 2.2]{FFT}.
By additivity on direct sums, subadditivity on sums and the contraction
bound, as in \cite[Section 3]{FFT},
\[
 (V_-V_+)^{\Delta/R_0}\ge 2\cdot2^{2\Delta h/R_0}-2a.
\]
It follows that each $V_\pm/a\ge(31/16)^{100/51}/2>1.81$.

For clarity, the spectral rules used below are multiplicativity, monotonicity
under local maps, subadditivity of value, closed sublevels, and a price of
the semiperimeter times the logarithm of the alphabet size for a shared
diagonal label (segment length for two sites). Set
$l=\sqrt{1+z^2}/4$ and $\Lambda=k^{2l/\Delta}$. Tensoring by $I_k$
shares the position between $x,u$ only, giving the lower bound
$1.81a\Lambda$. For a block row with $s>0$ occupied blocks share that
same position and a choice among $s$ labels between $u,v$. A linear map
at $u$ supplies the entries of each block. Its value is at most
$\Lambda s^{z/\Delta}\le\Lambda 2^{4/5}$. For rank $r>0$, factor through
$r$ coordinates at the midpoint of $xu$. Share the $2a$ block labels
among this midpoint and $u,v$, the $k$ positions between the midpoint
and $u$, and the $r$ coordinates between the midpoint and $x$. Contract
with the two factors there and at $x$, respectively. With
$\tau=(l+\sqrt{1+9z^2}/4+z)/2$ the resulting price is at most
\[
 \tau(1+h)+l\log_2 k+l\log_2 r
 \le \Delta(h-7)+2l\log_2 k ,
\]
because $(\tau+l-\Delta)h\le z^2 h\le11$, $\tau,\Delta\le1$ and
$100l\ge25$. Zero contributions have value zero. Summing the row
values and the rank contribution gives at most
$(2^{4/5}+2^{-7})a\Lambda$ even on the closure, proving the separation.

For a connected $d$-regular multigraph on $m\ge2$ vertices, take one orientation
of each nonloop edge with multiplicity to form $E$ and let $D_*$ list all
$m^2$ ordered pairs. Define
\[
 c(G)=\inf\{j/b:\ P_E^{\oplus j}\succeq P_{D_*}^{\oplus b},
                     \quad j,b\ge1\text{ integers}\}.
\]
\begin{lemma}\label{lem:seed-growth}
At each fixed positive degree $d$, $c(G)/m$ tends to infinity with $m$.
\end{lemma}
\begin{proof}
Suppose there are conversions with $j/b=O(m)$ along an unbounded
sequence. Write $w=j|E|=O(m^2b)$. Choose $a\in\{m-1,m\}$ invertible
in $K$. Use Lemma~\ref{lem:chart} twice, with a local Fourier operation
between the two transfers. At the constant term of the first transfer,
vertex $v$ has the column $(x_{uv})_u$ of $b$-vectors. It sends the new
row $x'_{vi}=\sum_{u\le a}(H_a)_{iu}x_{uv}$ for $i\le a$ to the second
transfer. Unused rows and entries are zero. Reading the first $a$
output vertices gives a regular transfer with constant term
$H_a\otimes I_{mb}$. There are at most $s=2w+3m^2b$ scalar states,
including the intermediate rows. Group all states by vertex. Each block
reads at most $d+2$ blocks counting its own input and state.

We spell out the closure step of \cite[Lemma 3.2]{WW}. For a system
$z=Cz+Ex$ with state readout and $I-C$ invertible, replace the update by
$z=(C\otimes L)z+(E\otimes L)x$ on $p$ copies. Take $L$ to be one
unipotent Jordan block. In the cyclic basis generated by an end vector,
zeroing the last column gives a nilpotent $L_0$ of index $p$. Both
systems are invertible, by triangularity and nilpotence respectively.
Subtracting their equations bounds the transfer difference in rank by
$s$, since it factors through $I_s\otimes(L-L_0)$ (using the actual
state count if smaller). The nilpotent transfer reads at most $(d+2)^p$
input blocks per output block by expanding its dependencies to depth $p$.
In the triangular time basis scale output copy $i$ by $u^i$ and input
copy $i$ by $u^{-i}$, choosing the lower triangular convention. For
$u\ne0$ the rank and block support bounds persist. The unipotent transfer
is now polynomial in $u$ with constant term the original transfer tensored
with $I_p$, after regrouping.

Append identity columns to the sparse summand. Every $K$-polynomial
vanishing on sums of the indicated ranks and supports also vanishes on
such sums over $K((t))(u)$, by parameterizing the rank term by two factors
and fixing a support pattern, since $K$ is infinite. Specialize the
\emph{total} transfer first at $u=0$, then at $t=0$. We obtain inclusion
of $[I_a\mid H_a]\otimes I_{mbp}$ in the closure with rank bound $s$
and sparsity $(d+2)^p+1$. Now
$p=\lceil 2^{100}s/(amb)\rceil$ stays bounded, contradicting
\eqref{eq:seed-block} with $k=mbp$ for large $m$.
\end{proof}

\subsection{From the conversion cost to a rank}

We detail the algebra behind \cite[Lemmas 4.1--4.2]{WW} to specify the
change of ground field. On matrices of linear forms there is a nonnegative
function $f$, additive on direct sums and monotone under $\succeq$, with
\[
 f(P_E)=1,\qquad f(P_{D_*})=c(G).
\]
Indeed a normalized ordinary rank after evaluation with some edge difference
nonzero gives feasibility of all conditions except the second equality.
Connectivity implies that any row or column of forms is obtained from
$P_E$ by constant multipliers, since edge differences span the forms.
Thus $f$ is bounded by either matrix dimension. Each bound, including
nonnegativity by comparison with zero, follows from finitely many
constraints. In particular $c(G)$ is finite, and any feasible $f$ gives
$f(P_{D_*})\le c(G)$.

For rational $r<c(G)$ add $f(P_{D_*})\ge r$. Infeasibility would be
witnessed by a finite subsystem by compactness of the product of the
bounding intervals. Rational Farkas separation would then express
$r'[P_E]-[P_{D_*}]$, for some rational $r'<r$, as a nonnegative rational
combination of $[X]-[Y]$ for $X\succeq Y$, modulo the span of direct-sum
relations on these formal symbols. Indeed the new constraint must have
positive multiplier by the previous feasibility, so normalize it to one.
The constraint coefficients count symbols over the rationals in every
characteristic. Evaluation at the feasible rank gives $r'\ge0$. Clear
denominators by $b$, put $j=br'$, and gather the negative terms on the
other side. Each additivity relation contributes identical direct sums
up to permutations, yielding
\[
 P_E^{\oplus j}\oplus Z\succeq P_{D_*}^{\oplus b}\oplus Z
\]
for a fixed auxiliary sum $Z$ containing the $Y$ terms as well. Generate
$Z$ from a fixed number $v$ of copies of $P_E$ and reuse it $k$ times.
Then $c(G)\le(kj+v)/(kb)$, a contradiction as $k\to\infty$.
Compactness as $r$ increases to $c(G)$ gives $f$.

Write $\mathcal A=K\oplus L$, with $L$ the space of linear forms and
$L^2=0$. For a constant matrix $A$ and a matrix $P$ of forms put
\[
 P_A=(\ker A\xrightarrow{P}\operatorname{coker}A),\qquad
 \rho(A+P)=\operatorname{rank}A+\tfrac12 f(P_A).
\]
The induced matrix is read in arbitrary constant bases. This is a
Sylvester rank. It vanishes at zero, is one on the scalar identity and
adds on direct sums. Restricting a domain or quotienting a codomain by
$t$ dimensions lowers $f$ by at most $t$, by splitting off the deleted
columns or rows and using the dimension bound. In the product
$(A+P)(B+Q)$, further projecting the induced linear part to
$\operatorname{coker}A$ leaves a map factoring through $P_A$ and costs
at most $\operatorname{rank}A-\operatorname{rank}(AB)$. Restricting
instead to $\ker B$ leaves a map factoring through $Q_B$ and costs
at most $\operatorname{rank}B-\operatorname{rank}(AB)$. This bounds
$\rho$ of the product by each factor rank.

For upper triangular blocks, $f$ dominates the sum of the two diagonal
values by scaling the first block row and inversely scaling the first
block column, then specializing the off-diagonal block to zero. If the
constant diagonal blocks are $A,B$ and the upper block is $C$, the extra
constant rank is $t=\operatorname{rank}(g:\ker B\to\operatorname{coker}A)$
where $g(y)=[Cy]$. The kernel projects onto $\ker g$ with kernel $\ker A$.
The cokernel projects onto $\operatorname{coker}B$ with kernel
$(\operatorname{coker}A)/\operatorname{im}g$. In bases adapted to these
sequences the induced linear part is upper triangular, with $P_A$ projected
by $\operatorname{im}g$ and $Q_B$ restricted to $\ker g$. The possible
loss of $2t$ in $f$ cancels against the gain in constant rank. Hence
$\rho$ too dominates the sum of diagonal ranks, including for rectangular
blocks.

\subsection{Subobjects, sections and flags}

For a commutative algebra $\mathcal A$ as above with any Sylvester rank,
a positive primitive (pp) subobject of ambient power $r$ is a rule on all
$\mathcal A$-modules $M$ of the form
\[
 X(M)=\{x\in M^r:\exists y,\ Ax+By=0\},\qquad
 \nu(X)=r-\rho([A\ B])+\rho(B).
\]
Use pointwise inclusion and equality. Intersections and sums give a
modular lattice with bottom $0$ and top $M^r$. Its dimension $\nu$ is
well defined, increasing and additive on products, with
\[
 \nu(X\wedge Y)+\nu(X\vee Y)=\nu(X)+\nu(Y).
\]
Here are the details including the sign convention. If $Y$ is given by
$Cx+Dz=0$, the intersection has matrix
$Z=\left(\begin{smallmatrix}A&B&0\\C&0&D\end{smallmatrix}\right)$.
Putting the $B$ columns first and using the triangular rank axiom bounds
the intersection dimension by that of $Y$, and likewise by that of $X$.
If $X\le Y$, use the module generated by the coordinates of $x,y$ modulo
the rows of $[A\ B]$. Express the witnesses $z$ there by a matrix $V$.
This gives $[C\ 0]+DV=U[A\ B]$ for some $U$. Substituting
$z=z'+V(x,y)^{\mathsf T}$ in block notation and subtracting the
corresponding rows shows $\rho(Z)=\rho([A\ B])+\rho(D)$.
This proves monotonicity and independence of presentation. For the sum
impose $Au+By=0$ and $C(x-u)+Dz=0$. The full rank is the sum of the
two presentation ranks by the change $(x,u)\mapsto(u,x-u)$. The
auxiliary matrix has rank $\rho(Z)$ by negating its second row block
and the $z$ columns. This proves the identity. Products follow directly
from block diagonals.

Projection onto a coordinate subtuple has image dimension equal to
the original dimension minus that of the fibre over zero. Indeed for
$Ax+By+Cz=0$ with $z$ auxiliary, projecting to $x$ moves $B$ into
the auxiliary matrix. The two terms involving $\rho([B\ C])$ cancel
when adding the dimension of the zero fibre. Applying both projections
to a graph gives rank-nullity for linear maps on these subobjects.

A section $B/A$, $A\le B$, uses the interval $[A,B]$ with dimension
$\nu_I(X)=\nu(X)-\nu(A)$. In a product of sections use pp preimages
in the product of the upper endpoints containing the product of the
lower endpoints, and subtract the dimension of the latter. For a
projection of such a preimage onto the first factor, the preimage of
the zero fibre in the remaining factors is exactly the ordinary fibre
over zero. One can subtract the first lower endpoint with the remaining
coordinates zero. Thus the projection formula descends, since the
subtractions add. Graphs of scalar matrices on repeated copies of a
section are pp in this sense, by requiring the output minus the linear
combination to belong to the lower endpoint. All these calculations
apply without a module realizing the rank.

A finite flag $F$ is a decreasing left-continuous step function of real
height with finitely many steps, equal to the top far to the left and the
bottom far to the right. Define a joint mass by
\[
 \mu_{FG}([s,\infty)\times[t,\infty))=\nu(F(s)\wedge G(t)),\qquad
 d(F,G)^2=\int(x-y)^2\,d\mu_{FG},\qquad
 \|F\|^2=\int x^2\,d\mu_{FF}.
\]
Use relative dimension in a section. Taking two differences gives
nonnegative masses by modularity and monotonicity. Their sum is the
ambient dimension. For nonnegative heights, identifying zero distances
and completing gives a Hadamard space by \cite[Section 5.3]{WW}, adapting
\cite[Section 2.3.8]{Cornut}. We recall why the argument applies here.

List the two chains in increasing order $A_i,B_j$ starting at index zero
with the bottom and ending with the top. For a down-set $I$ of the grid
of positive indices let $L(I)$ be the join of $A_i\wedge B_j$ over $I$.
For a minimal missing $(i,j)$ the intersection of $A_i\wedge B_j$ with
$L(I)$ is $(A_{i-1}\wedge B_j)\vee(A_i\wedge B_{j-1})$. Indeed a member
is a sum of an element of $A_{i-1}$ and one of $B_{j-1}$, which must then
also lie in $B_j$ and $A_i$, respectively. Thus dimensions on grid
down-sets add the joint masses, and intersections have the dimension
of the intersected down-sets. Interpolating the two heights linearly
at every grid point gives a segment with weighted Euclidean distances.
For any third level $C$, the function $g(I)=\nu(C\wedge L(I))$ is
supermodular. This follows from the dimension identity since meeting
comparable elements of equal dimension with $C$ preserves that equality.
For nonnegative decreasing grid heights $c_p$, the integral of
$g(\{p:c_p\ge s\})$ over $s>0$ equals the minimum over linear extensions
of $\sum_i c_{p_i}(g(I_i)-g(I_{i-1}))$, where $I_i$ are prefixes.
Supermodularity bounds each sum from below by integrating the increments
on prefixes intersected with the level set. Decreasing height order
attains equality. This concavity, integrated over the third flag, gives
the CAT(0) squared distance inequality along the segment by expanding
the square. Its nonnegative left side gives the triangle inequality by
optimizing the segment parameter. The same inequality makes segments
with Cauchy endpoints Cauchy at each parameter, so it extends to the
completion. Countability and rational heights give separability.
Signed heights in finite estimates on sections are allowed by translating
all heights together into the nonnegative range, preserving distances.
The norm always uses height zero as reference.

\begin{theorem}[Flag spaces without ports]\label{thm:seed}
For each countable algebraically closed $K$, let $\mathcal C_K$ consist of
the completed nonnegative flag spaces on ambient power two for all
finite-dimensional commutative square-zero extensions $K\oplus L$
with Sylvester ranks, together with finite rescaled Euclidean products.
This class of Hadamard spaces has no ports in the sense of \cite{Entropy}.
\end{theorem}
\begin{proof}
For each connected regular multigraph of order at least two take the constructed
$\rho$ and the rule $Y_v$ given by $y=\lambda_v x$. It has dimension
one and $\nu(Y_u\wedge Y_v)=1-\rho(\lambda_u-\lambda_v)$ by elimination.
Give it height one, with its complement in the dimension count at height
zero. The squared distances are $2\rho(\lambda_u-\lambda_v)
=f(\lambda_u-\lambda_v)$. Their mean over independent uniform vertices
is $c(G)/m^2$ and their mean over a uniform vertex followed by a uniform
edge end is $2/(md)$. Loops contribute zero. The ratio
$dc(G)/(2m)$ diverges by Lemma~\ref{lem:seed-growth}. Disconnected graphs
allow nonconstant placements constant on each component. Consequently
no fixed positive degree admits unbounded orders with a common
Poincar\'e bound over the class.
\end{proof}
\section{A different clock speed on each wire}\label{sec:clock}
All vector coordinates in a rank calculation are copies of the same pp
section. Write $\nu$ for relative dimension, and
$r(A,B)=\nu(A)-\nu(A\wedge B)$ for the dimension seen modulo $B$.
For products of flag spaces we add estimates with dimensions in each
factor multiplied by its squared metric scale.

\begin{lemma}[A simultaneous cut]\label{lem:cut}
Consider an exact uniquely solvable local system with scalar
demands $\mathcal D$ and directed wires $\mathcal W$. Local states,
including outputs, may have simultaneous dependencies, with one
equation per state. Choose $L\ge1$ and let $S$ be multiplication by $z$ on
$K[z]/(z-1)^L$ in the basis $1,z,\ldots,z^{L-1}$. On each wire choose
an integer $0\le p_e\le L$. Let $U_v$ be a subobject of the $L$ copies
of the section, with $A_v^L\le U_v\le B_v^L$. Then
\begin{equation}\label{eq:cut}
 L\sum_{ij\in\mathcal D} r(A_i,B_j)
 \ \le\ \sum_{e=uv\in\mathcal W} r(S^{p_e}U_u,U_v).
\end{equation}
\end{lemma}
\begin{proof}
Run local equations on $L$ coordinates, with separate receipt variables
and equations $z_e^{\rm in}=S^{p_e}z_e^{\rm out}$. In the basis of
powers of $z-1$ every wire map is lower triangular with unit diagonal.
The whole system is invertible, with its original system on each time
diagonal. The transfer therefore has the prescribed identity on every
time diagonal when each external list is indexed by demands.
The scalar inverse acts on any repeated section.

Restrict inputs to $X=\prod_{ij\in\mathcal D} A_i^L$ and take
outputs modulo $\prod_{ij\in\mathcal D} B_j^L$. These restrictions
are unchanged by the basis change. The dimension of the resulting image
is at least the left side of \eqref{eq:cut}. Project to the first time output.
Its image has the diagonal dimension, and the zero fibre contains the
remaining image with first time input set to zero. Induct on time.

In the power basis, restrict each state at $v$ to $U_v$, writing $V$ for their
product. On $X\times V$ equation residuals lie in their respective
$U_v$, except that the receipt equation for $e=uv$ takes values in
$U_v+S^{p_e}U_u$. The residual image thus has dimension at most
$\nu(V)+\sum_e r(S^{p_e}U_u,U_v)$. The kernel projects injectively to
the inputs by uniqueness. All outputs there vanish in the stated
quotient. Rank-nullity proves the reverse estimate on the image dimension.
This reasoning uses no assumed order of evaluation.
\end{proof}

\section{Passing the cut inequality to the border}\label{sec:border}

We use the signed matrix comparison of Wang and Wu \cite[Sections~2 and~4]{WW}.
It includes local certificates with arbitrary witness multiplicity.
In such a certificate the two ends of each wire share a scalar unknown.
Each vertex imposes homogeneous linear equations on its own inputs,
proposed outputs and incident unknowns. For every input $x$ and
proposed output $y$, a simultaneous solution must exist exactly when
$y=x$, with both vectors ordered by the demand list. Private auxiliary
variables can be eliminated by projecting each local system.

\begin{lemma}[Signed divergence]\label{lem:divergence}
A local certificate exists if and only if $P_{\mathcal D}$ is an
actual left and right constant multiple of $P_{\mathcal W}$, before
taking closure. This holds in all characteristics.
\end{lemma}
\begin{proof}
Let $H$ be the coordinate space of the demands and $S_v,T_v$ the
projections on the coordinates originating and terminating at $v$.
Orient each wire and use $\epsilon_{ve}=+1$ at its tail and $-1$ at
its head. Omit self-loops, which are private variables.
The map $(x,y,z)\mapsto x-y$ vanishes on the kernel of the stacked
equations, so it factors through their residuals. Write it as a sum
of $H$-valued local linear combinations of equations. The contribution
from $v$ must be
\[
 S_v x-T_v y-\sum_{e\ni v}\epsilon_{ve}p_e' z_e ,
\]
since each external coordinate occurs at one vertex and the two
coefficients of each shared scalar cancel. Here $p_e'\in H$.
For $y=x$ choose witnesses $z_e=q_e' x$ linearly, by lifting a basis.
Thus $S_v-T_v=\sum_{e\ni v}\epsilon_{ve}p_e'q_e'$.
Multiplication by $\lambda_v$ and summation give the pencil
factorization. Conversely, comparing coefficients recovers these
identities, including at a suppressed reference vertex by summation.
Setting the displayed expressions to zero enforces $y=x$ by summation
and admits the indicated witnesses when $y=x$.
\end{proof}

There is a useful consequence for approximation. If a fixed wire list
gives transfers $y=Gx$ tending algebraically to the target $I$, factor
$Gx-y$ through the local residuals as above. The resulting signed
divergences are $G S_v-T_v G$, polynomial in $G$. Thus membership of
$I$ in the Zariski closure of the achievable transfers implies the
pencil comparison. This also applies to ordinary limits over $\mathbb C$.
For fixed $n,b,W$ there are finitely many wire lists up to renaming
the at most $2W$ used relay endpoints. One fixed pattern therefore
suffices for a closure argument with a uniform send budget.

\begin{proposition}[Border cut]\label{prop:border}
Suppose $P_{\mathcal W}\succeq P_{\mathcal D}$.
There is an orientation of the wire copies for which the inequality of
Lemma~\ref{lem:cut} holds for every admissible choice of the section,
restrictions, clock length $L$ and wire powers $p_e$. In particular,
the bound of Theorem~\ref{thm:main} obtained with direction-independent
wire estimates holds for this border comparison.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:chart} over the algebraically closed coefficient field
$K$. It gives a uniquely solvable local system over $K((t))$ on an
oriented sublist of the wires, with transfer $T(t)$ regular at zero
and $T(0)=I$. Pad unused wires by zero. We must allow poles in the
internal computation. All the dimensions below are taken over the
original section with scalars in $K$.

Fix the clock and apply $S^{p_e}$ on each wire $e$. Include as separate
unknowns the sent and received vectors, imposing one equation
$z_e^{\rm in}=S^{p_e}z_e^{\rm out}$ per wire. Include the outputs as
unknowns with their own defining equations. Write the full system as
$A(t)z=B(t)x$, with output selection $R$. In the triangular clock basis
each wire action is triangular with diagonal one. Thus $A(t)$ is
invertible, and $R A(t)^{-1}B(t)$ is triangular in clock time with
diagonal blocks $T(t)$. Off-diagonal blocks may have poles.

For any fixed Laurent matrix $M$, let $[M]_N$ act on coefficient
vectors of polynomials of degree less than $N$ by multiplication
followed by retention of powers $0,\ldots,N-1$. For compatible $M,P$,
\[
 \operatorname{rank}\big([M]_N[P]_N-[MP]_N\big)=O_{M,P}(1).
\]
Indeed if $M,P$ have pole orders at most $a,b\ge0$, respectively,
only the discarded intermediate coefficients of degrees $-b,\ldots,-1$
and $N,\ldots,N+a-1$ can affect the retained answer. This error
factors through at most $a+b$ copies of the intermediate coordinate
space. On the section an ordinary rank-$h$ scalar matrix has image
dimension at most $h\nu(\top)$ by rank factorization.

Use $N$ copies of the input restriction $X$ of Lemma~\ref{lem:cut}.
Restrict each state vector at $v$ to $U_v$ in every copy, including
outputs and receipts at their respective vertices. Denote the product
of all these state restrictions by $V_N$. On $X^N\times V_N$ take the
kernel $Z_N$ of the residual $[A]_N z-[B]_N x$. Each local residual
belongs to its own allowed space, since the scalar coefficient
operations mix only copies with identical restrictions. The receipt
equation at $e=uv$ has residual in $U_v+S^{p_e}U_u$ in each copy.
Consequently
\[
 \nu(Z_N)\ \ge\ N\nu(X)-N\sum_{e=uv\in\mathcal W}
                    r(S^{p_e}U_u,U_v).
\]
Although the clipped system can be singular, on $Z_N$ one has
\begin{align*}
 z-[A^{-1}B]_N x
  &=\big(I-[A^{-1}]_N[A]_N\big)z\\
  &\quad+\big([A^{-1}]_N[B]_N-[A^{-1}B]_N\big)x .
\end{align*}
The right side has image dimension $O(1)$, with the clock and section
fixed. Its kernel in $Z_N$ therefore projects injectively to an input
subobject of dimension at least $\nu(Z_N)-O(1)$. On that subobject
$[R A^{-1} B]_N x$ is an allowed output and hence vanishes modulo the
prescribed output restrictions.

The latter transfer is triangular in lexicographic order of clock time
and then retained power, with identity on each diagonal. Indeed the
clock basis change commutes with clipping, and $T(t)=I+O(t)$ has no
negative powers. The external restrictions are invariant under this
basis change. Applying the diagonal count of Lemma~\ref{lem:cut} yields
\[
 NL\sum_{ij\in\mathcal D} r(A_i,B_j)
 \ \le\ N\nu(X)-\nu(Z_N)+O(1)
 \ \le\ N\sum_{e=uv\in\mathcal W}r(S^{p_e}U_u,U_v)+O(1).
\]
Divide by $N$ and let $N$ tend to infinity. The argument uses no
continuity assumption on the rank as Laurent coefficients specialize.
\end{proof}

\section{Transport of flag distances}\label{sec:recentering}
\subsection{Two signed integrations}
For a flag $F_v$ write $P_v=\int x_+^2\,d\mu_{F_vF_v}$ and
$N_v=\int x_-^2\,d\mu_{F_vF_v}$, where $x_\pm=\max\{\pm x,0\}$.
Put $d_+(F,G)^2=\int (x-y)_+^2\,d\mu_{FG}$.
The two directional squares add to the ordinary squared distance.

\begin{lemma}[Variable powers]\label{lem:speeds}
Suppose \eqref{eq:cut} holds, as it does also under
Proposition~\ref{prop:border}. For finite flags on sections and
$1\le p_e\le L$, put $a_e=p_e/L$. Then
\begin{align}
 \sum_{ij\in\mathcal D}d_+(F_i,F_j)^2
 &\le \tfrac12\sum_{ij\in\mathcal D}(P_i+N_j)\notag\\
 &\quad+\sum_{e=uv\in\mathcal W}
 \left(\frac{4}{a_e} d_+(F_u,F_v)^2+8a_e(P_u+N_v)\right).
 \label{eq:speeds}
\end{align}
A wire with identical flags can be omitted by taking $p_e=0$.
\end{lemma}
\begin{proof}
Use $U_v=\prod_{t=0}^{L-1} F_v(s_t)$ with nonincreasing levels. Take
$A_v=F_v(a)$, $B_v=F_v(b')$. For each $h>0$ use the two rows
\[
\begin{array}{c|ccc}
 &a&s_t&b'\\ \hline
 +&h&(1-t/(2L))h&h/2\\
 -&-h/2&-(1/2+t/(2L))h&-h .
\end{array}
\]
Divide \eqref{eq:cut} by $L$, integrate each row against $2h\,dh$ on
$(0,\infty)$ and add. A demand contributes the integral against its joint mass of
\[
 G(x,y)=(x_+^2-4y_+^2)_++(y_-^2-4x_-^2)_+,
\]
by integrating the indicator $x\ge a,\ y<b'$. For $X,Y\ge0$,
$(X-Y)_+^2\le (X^2-4Y^2)_++X^2/4$. On $[0,X/2]$ subtract the
first term and check the endpoints of the convex quadratic in $Y$.
For $Y\ge X/2$ the claim is immediate. Splitting at zero gives
\[
 (x-y)_+^2\le 2G(x,y)+\tfrac12(x_+^2+y_-^2).
\]

On wire $e$, each of the first $L-p_e$ columns sends $t$ to $t+p_e$.
For the positive row the integrated defect per column has integrand
$(X^2/u^2-Y^2/v^2)_+$ with $X=x_+$, $Y=y_+$,
$1\ge u>v\ge1/2$, $u-v=a_e/2$. The negative row has the same
description with $X=y_-$, $Y=x_-$ and the appropriate absolute
thresholds. In either case
\[
 (X^2/u^2-Y^2/v^2)_+\le\frac{(X-Y)_+^2}{u^2-v^2}
 \le \frac{2}{a_e}(X-Y)_+^2 .
\]
When the left side is positive, the first inequality reduces to
$(Xv/u-Yu/v)^2\ge0$. The two positive-difference squares sum to
at most $(x-y)_+^2$. Averaging the columns and doubling gives the
first wire term.

Each remaining column can reach many rows, yet has just one source.
In the positive schedule its image dimension is bounded by
$\nu(F_u(h/2))$. In the negative schedule even on the full source section
the column modulo $U_v$ kills $F_v(-h/2)$, so costs at most
$\nu(\top)-\nu(F_v(-h/2))$. Integration gives $4(P_u+N_v)$.
Subadditivity of image dimension, averaging and doubling give the second
wire term. With power zero and identical flags the entire defect is zero.
\end{proof}
\subsection{A common centre from finite chains}
A large common component in the flags would make the last term of
\eqref{eq:speeds} uncontrolled. The construction below uses only finite
chains of actual pp subobjects. It is related to slope filtrations
\cite{Cornut}.

\begin{lemma}[Finite recentering]\label{lem:center}
Let $\pi$ be a probability on the terminals and put
$V=\mathbb E_{\pi\otimes\pi}d(F_i,F_j)^2$.
For a finite list of finite flags, including those of the relays, and
$\xi>0$, there are flags $G_v$ in a finite product of sections with
\begin{align*}
 d(G_u,G_v)&\le d(F_u,F_v),&
 M:=\mathbb E_\pi\|G_i\|^2&\ge V/4,\\
 V':=\mathbb E_{\pi\otimes\pi}d(G_i,G_j)^2&\ge 2M-\xi,&
 \|G_v\|^2&\le 2\mathbb E_\pi d(F_v,F_i)^2+2M .
\end{align*}
\end{lemma}
\begin{proof}
Work in one factor, with heights translated into $[0,H]$, $H>0$.
Set
\[
 D(X)=\mathbb E_\pi\int_0^H\nu(X\wedge F_i(s))\,ds,\qquad
 f_a(X)=D(X)-a\nu(X).
\]
These are supermodular since $(X\wedge Z)\vee(Y\wedge Z)\le
(X\vee Y)\wedge Z$ and dimension is modular. On a grid
$0=a_0<\cdots<a_k=H$ of mesh at most $\delta$, choose $C_j$ whose
total deficit $\sum_j(\sup f_{a_j}-f_{a_j}(C_j))$ is at most $\epsilon$.
Take $C_0=\top,C_k=\bot$, which are optimal at their respective endpoints.

Sort the list by inserting each entry into its preceding decreasing chain,
using adjacent replacements $(X,Y)\mapsto(X\vee Y,X\wedge Y)$ from right
to left. Inserting $Y$ into $X_1\ge\cdots\ge X_r$ leaves at position
$2\le j\le r$ the element $(X_j\vee Y)\wedge X_{j-1}$,
with extremes $X_1\vee Y$ and $X_r\wedge Y$.
The list is thus nested. For positions with slopes $a<b$ the change in
their sum of objective values is at least
$(b-a)(\nu(Y)-\nu(X\wedge Y))\ge0$. The new deficits $\epsilon_j$
still sum to at most $\epsilon$.

For consecutive slopes $a=a_j,b'=a_{j+1}$ set
$A=C_{j+1}$, $B=C_j$, $I=[A,B]$. Form the flag
$F_v^I(s)=(F_v(s)\wedge B)\vee A$, then translate its heights
by $-a$ to obtain $G_v^I$. Before translation the marginal upper tails
sum over sections to the original tails by telescoping. The sum of
joint upper tails can only increase, since the intersection of the two
induced levels contains the induced intersection. Thus pure second
moments are preserved and mixed moments can only increase, by integration
on $[0,H]^2$. Common translations preserve distances. The product of the
new flags is therefore nonexpanding.

For $X\in I$ the mean integral of its intersection dimensions with the
induced flags equals $D(X)-D(A)$, by the modular law. Approximate
optimality at the two endpoints gives
\[
 D(X)-D(A)\le b'\nu_I(X)+\epsilon_{j+1},\qquad
 D(B)-D(A)\ge a\nu_I(B)-\epsilon_j.
\]
Integrate the first estimate at $X=F_i^I(s)$ over $s$ and $i$. Writing
$x,y$ for unshifted heights under the averaged joint mass for two
independent terminals in $I$ gives
$\int xy\le b'\int x+H\epsilon_{j+1}$ and
$\int y\ge a\nu_I(B)-\epsilon_j$. Hence
\[
 \int(x-a)(y-a)\le \delta H\nu_I(B)+H(\epsilon_j+\epsilon_{j+1}).
\]
It follows that $V'\ge2M-2\delta H\nu(\top)-4H\epsilon$.

Let $C$ be the reference flag with height $a_j$ on each section
$[C_{j+1},C_j]$. The marginal of $F_v$ paired with this height is
exactly that of $F_v^I$ by taking differences of joint tails. Therefore
$\|G_v\|^2=d(F_v,C)^2$. The two remaining assertions follow by the
triangle inequality through $C$ or through a random terminal.
Choose $\delta,\epsilon$ small enough and sum over factors with an
allocation of the allowed error.
\end{proof}

\begin{theorem}[Metric transport]\label{thm:transport}
Suppose the demand list has length $N$ and relative frequencies
$\pi_i\pi_j$. Under the border comparison, for every placement $x$ in
a member of $\mathcal C_K$ one has
\begin{align}
 N\,\mathbb E_{\pi\otimes\pi} d(x_i,x_j)^2
 &\le 416\,\operatorname{diam}(x)\sum_{uv\in\mathcal W}d(x_u,x_v),
 \label{eq:bounded}\\
 N\,\mathbb E_{\pi\otimes\pi} d(x_i,x_j)
 &\le C_0\sum_{uv\in\mathcal W}d(x_u,x_v) . \label{eq:first}
\end{align}
Here $C_0$ is absolute and the diameter includes all vertices.
\end{theorem}
\begin{proof}
For finite flags of diameter $D_0>0$, apply Lemma~\ref{lem:center}.
We have $V'\le V\le D_0^2$, so every new squared norm is at most
$3D_0^2+\xi$. Use \eqref{eq:speeds} on the new product. The left side
is $NV'/2$ by symmetry, and the demand term on the right is $NM/2$.
For wire $uv$ write $d_e=d(x_u,x_v)$ and take $p_e/L\to d_e/D_0$,
using positive powers tending to zero in ratio if $d_e=0$.
The first wire term is bounded in the limit by $4D_0d_e$ and the second
by $16(3D_0^2+\xi)d_e/D_0$. Since
$V'/2-M/2\ge V/8-\xi/2$, letting $\xi\downarrow0$ gives
\eqref{eq:bounded}. Zero diameter is immediate. Approximate finitely
many points by finite flags to pass to the completion.

For \eqref{eq:first} put $F=\mathbb E_{\pi\otimes\pi}d(x_i,x_j)$
and choose a terminal $o$ with $\mathbb E_\pi r_i\le F$ for
$r_v=d(x_o,x_v)$. Pairs with $d(x_i,x_j)\ge\max(r_i,r_j)/4$ contribute
at least $F/2$. For each dyadic $s=2^k$, $k\in\mathbb Z$, move every
point along its segment from $x_o$ to radius $\phi_s(r)$, where
$\phi_s(r)=r$ on $[s/2,2s]$, is zero off $[s/4,4s]$, and is linear
on each gap. This is a $4$-Lipschitz map. Indeed bring the farther point
to the nearer radius, contract both by the same fraction using CAT(0)
convexity, then account for the difference of the two target radii
using the scalar Lipschitz constant two. Each point is active at most
five times. Thus the resulting distances $d_s$ satisfy
$\sum_s d_s(u,v)\le40 d(x_u,x_v)$ and each diameter is at most $8s$.

For a contributing pair of positive distance choose
$s\le r_{\max}<2s$. The farther point stays fixed. If the nearer
radius is below $s/2$, the new distance is at least $r_{\max}/2$,
and otherwise both points stay fixed. In either case
$d_s(i,j)^2/s\ge d(x_i,x_j)/8$. Apply \eqref{eq:bounded} at each
scale, divide by $s$ and sum. Only finitely many terms are active.
\end{proof}
\section{From pair entropy to ordered neighbours}\label{sec:entropy}
For a pair law $\mu$ write $\mathcal E_\mu(x)=\mathbb E_\mu d(x_i,x_j)^2$
and $H_\mu=H_\mu(Y\mid X)$. We use the following external result.

\begin{theorem}[Pair laws, {\cite[Corollary 5.2]{Entropy}}]\label{thm:pair}
Let $\alpha$ be a symmetric pair law on a finite set and $\tau$ another
pair law. If $\mathcal E_\tau\le\beta\mathcal E_\alpha$ for every
placement in every member of a class of Hadamard spaces without ports,
then $H_\tau\le C(1+\beta)(1+H_\alpha)$ for an absolute $C$.
\end{theorem}
The marginals can differ. Theorem~\ref{thm:seed} supplies the required
class without a complexity assumption. We derive a first-moment form by
optimizing squared-distance matrices. For simultaneous placement by
other methods see \cite[Lemma 2.3]{DF} and \cite[Lemma 6.4]{Zhou}.

\begin{lemma}[First moment of a placement]\label{lem:optim}
Suppose the support of a symmetric pair law $\alpha$ connects the support
of a probability $\pi$. List the latter masses in decreasing order
$\pi_{(1)},\pi_{(2)},\ldots$ and put
$A(\pi)=\sum_{j\ge2}\pi_{(j)}\sqrt{\log j}$.
There is a placement in $\mathcal C_K$ with $\mathcal E_\alpha\le1$ and
\begin{equation}\label{eq:optim}
 \mathbb E_{\pi\otimes\pi} d(x_i,x_j)
 \ \gtrsim\ A(\pi)/\sqrt{1+H_\alpha}.
\end{equation}
\end{lemma}
\begin{proof}
Take $\pi$ supported at two or more points, the other case being immediate.
Consider all terminal squared-distance arrays $D$ on this support with
$\mathcal E_\alpha\le1$. Their closure is compact by following paths of
positive mass, and convex by rescaled products. Maximize
$F(D)=\sum_{i\ne j}\pi_i\pi_j\sqrt{D_{ij}}$ on the closure. A maximizer
$D^*$ is positive off the diagonal. Indeed a separating array exists by
products of two-point placements. Mixing in weight $t$ of it would gain
order $\sqrt t$ at a zero entry while losing at most $O(t)$ elsewhere.

Put $w_{ij}=\pi_i\pi_j/\sqrt{D^*_{ij}}$ off the diagonal, zero on it,
$Z=\sum w_{ij}$, $\tau=w/Z$, $F_*=F(D^*)$. The derivative towards
each feasible $D$ is nonpositive, giving $\sum w_{ij}D_{ij}\le F_*$.
Rescaling yields $\mathcal E_\tau\le (F_*/Z)\mathcal E_\alpha$ on
every placement, including those of zero energy by connectivity.
Randomly assigning either of two points independently and uniformly
gives $F_*/Z\ge1$ by taking expectations, since $\tau$ has no diagonal.
Consequently Theorem~\ref{thm:pair} gives
\[
 Z(1+H_\tau)\lesssim F_*(1+H_\alpha).
\]
By Cauchy--Schwarz,
\[
 \left(\sum_{i\ne j}\pi_i\pi_j\sqrt{1-\log\tau(j\mid i)}\right)^2
 \le F_* Z(1+H_\tau).
\]
In each row the $k$th largest conditional probability is at most $1/k$.
The corresponding increasing costs are at least $\sqrt{\log(k+1)}$.
The rearrangement inequality minimizes the weighted sum by pairing the
largest available masses with the cheapest costs. Even after deleting
$\pi_i$, the $k$th largest remaining mass is at least $\pi_{(k+1)}$.
Thus the left side is at least $A(\pi)^2$. Approximate the maximizing
array within a factor two in objective value.
\end{proof}

\subsection{A comparison measure and a truncation}
Write $\eta_e$ for the fair orientation of a wire and $r_v(u)$ for the
position of $u$ in a list of the distinct neighbours of $v$, starting at
one. Discard loops. Put $r_e=\max\{r_u(v),r_v(u)\}$.
The following elementary estimate will be useful. Allow vertices to be
combined in classes of size at most two, retaining the original ranks on
crossing wires. For any mixture of fair orientations of these wires
pushed to the classes, with mixing weights $a_e$ summing to one,
\begin{equation}\label{eq:rankcode}
 H(Y\mid X)\le 2+2\sum_e a_e\log r_e .
\end{equation}
Indeed, given the origin class, first specify its original vertex using
one bit. At that vertex the distribution $1/[r(r+1)]$ on positive
integers gives a cross-entropy upper bound on the rank entropy. The
rank specifies the neighbour class, and
$\log(r(r+1))\le1+2\log r$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
All terminals are connected by used wires. More generally, specializing
the $\lambda_v$ to a cut indicator minus its value at the reference vertex
shows that the number of crossing wires dominates the number of crossing
demands, since rank sublevels are closed. Singleton cuts give
$W\ge n(n-1)b$.

For $n\ge3$, contract every edge with $r_e=1$.
The underlying distinct links form a matching, so there are $m\ge\lceil n/2\rceil$
classes containing a terminal. Write $\pi$ for the uniform law on those
classes, $h=\log m\ge1$. For crossing wires set
\[
 l_e=\min\{h,\log r_e\}\ge1,\qquad B=\sum_{e\ {\rm crossing}}\sqrt{l_e}>0.
\]
Call a crossing wire short if $\log r_e<h$. Use the finite measure
\[
 \gamma=\sum_{\rm short}\frac{\eta_e}{\sqrt{l_e}}
       +\frac{B}{h}\,\pi\otimes\pi,\qquad Z=\gamma(\text{all pairs}),
 \qquad \beta=\gamma/Z ,
\]
where endpoints are now classes. Then $Z\le2B$ and
$Z(1+H_\beta)\lesssim B$. Indeed one bit distinguishes the two parts,
\eqref{eq:rankcode} bounds the contribution of short wires after
normalization, and the second part contributes at most $B$ before
normalization. This also covers an empty short part.

Since $A(\pi)\gtrsim\sqrt h$, by Lemma~\ref{lem:optim} and rescaling there
is a placement with
\[
 \mathcal E_\gamma\le1,\qquad
 \mathbb E_{\pi\otimes\pi}d\ge c\sqrt{h/B},\qquad
 \mathbb E_{\pi\otimes\pi}d^2\le h/B .
\]
Choose a terminal class with mean squared distance at most $h/B$.
Clip all points to its closed ball of radius $R=4\sqrt{h/B}/c$.
The radial projection is nonexpanding in a Hadamard space. The decrease
in mean distance is at most $2\mathbb E_\pi(r-R)_+\le 2h/(BR)$,
where $r$ is distance to the centre. Thus at least half the lower estimate
survives. The sum of lengths of short wires is at most $\sqrt B$ by
Cauchy--Schwarz applied with weights $1/\sqrt{l_e}$. Each other crossing
wire has length at most $2R$ and there are at most $B/\sqrt h$ of them.
The total is $O(\sqrt B)$.

Lift the placement back to the original vertices. Within each class all
distances vanish. The mean terminal distance is at least $(m/n)^2$ times
the mean for one representative per class. Thus by Jensen the mean
square is $\gtrsim h/B$. By \eqref{eq:bounded} and the diameter bound,
$n^2b\,h/B\lesssim\sqrt{h/B}\sqrt B$. Since $h\ge(\log n)/2$, we get
$B\gtrsim n^2b\sqrt{\log n}$. Each wire contributes at least its charge
in $B$ to the sum of the two endpoint charges in \eqref{eq:main}.
This proves the claim.
\end{proof}

\begin{corollary}[Unequal demands]\label{cor:uneven}
Under the hypotheses of Theorem~\ref{thm:transport},
\begin{equation}\label{eq:port-uneven}
 N\sum_{j\ge2}\pi_{(j)}\sqrt{\log j}
 \ \lesssim\ \sum_{e\in\mathcal W}\sqrt{1+\log r_e}.
\end{equation}
\end{corollary}
\begin{proof}
With at least two positive masses, apply Lemma~\ref{lem:optim} to
the normalization of $\sum_e\eta_e/\sqrt{1+\log r_e}$ without
contraction. The support connects the terminals of positive mass by
the cut inequality. The total mass times one plus its normalized
conditional entropy is bounded by a constant times the right side
of \eqref{eq:port-uneven} by \eqref{eq:rankcode}. Rescale to make the
unnormalized squared energy at most one. Apply Cauchy--Schwarz to
the wire lengths and use \eqref{eq:first}.
\end{proof}
\section{Building networks on the terminals alone}\label{sec:cores}
We give the input for the vertex-budget theorem. We use the fixed radix
construction of \cite[Section 5]{FFT}, the cutoff idea also used in
\cite[Section 4]{Zhou}, and the two-prime integer conversion of
\cite{Nunley}. We include a direct reduction of small degrees to large
ones to specify where the degree dependence enters.

\begin{theorem}[Terminal networks]\label{thm:cores}
Let $3\le D\le n-1$, $R=1+\log n/\log D$. For each fixed $\theta>1/2$
there is a simple graph of maximum degree at most $D$ on the $n$ terminals
with a causal integer schedule of peak at most
$C_\theta(nb/D)R^\theta$ and total volume at most $C_\theta n^2bR^\theta$.
The graph and schedule are independent of the abelian group of symbols.
\end{theorem}

\begin{lemma}[Distributing packets]\label{lem:distribute}
Suppose $128\le D\le n-1$. A schedule on $n$ vertices of support degree
at most $D/128$ and incident volume at most $U$ per vertex can be simulated
on the same vertices at degree at most $D$ with peak at most
$\lceil128U/D\rceil$ and at most twice the volume.
\end{lemma}
\begin{proof}
The case $U=0$ is immediate. Divide the uses of each unordered link into
packets of at most $\lceil128U/D\rceil$ uses. Rounding once per neighbour
gives packet degree at most $D/64$, hence at most $nD/128$ packets.
Greedily give each packet an edge-disjoint two-hop path. As intermediate
exclude its endpoints, all their neighbours already used in the physical
graph, and vertices serving as intermediate at least $\lfloor D/8\rfloor$
times. The last group has size at most $n/8$. Current degrees are at most
$D/64+2\lfloor D/8\rfloor\le17D/64$. Thus fewer than $n$ vertices are
excluded. Route each use immediately at its prescribed time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cores}]
It suffices to take $b=1$ and $1/2<\theta<1$. First suppose $D>(\log n)^2$.
Set $c=\lfloor\sqrt D\rfloor$, $P=R^\theta$.

\paragraph{A fixed radix program.}
For $p=2,3$ pad the terminal array to order $m=p^j\in[n,pn)$ with zeros.
Indices are in $\mathbb F_p^j$. The two free within-row permutations
around the middle step in
\[
 (i,k)\ \longmapsto\ (i,k-i)\ \longmapsto\ (k,k-i)\
 \longmapsto\ (k,i)
\]
implement a transpose. The middle step translates row indices by the
column label. A Fourier transform in the row direction, a diagonal
depending on the column, and the inverse perform it. All columns use
the same schedule. Write $\zeta=\exp(2\pi\mathrm i/p)$.
Each column uses a linear program over $\mathbb Z[1/p,\zeta]$
with a store of $c$ scalars and $O_\theta(nP)$ reads and writes to
unbounded external storage.

Here is the justification for the cutoff. The finite template of
\cite[Section 5]{FFT}, after expansion of the fixed auxiliary ring,
computes $W_0$ independent $Af$-digit transforms with $\sigma$ calls
for every $f\ge1$, with $A>1$ and $\sigma/W_0<A^\theta$. Each call
uses $f$-digit transforms on fibres covering one work row of $p^{Af}$
entries. The other operations take a bounded number of linear passes
with permutations, or linear scalar gate count. A binary gate can be
simulated by two reads and one write. Choose a fixed $r$ with
$u=(\sigma/W_0)(1+W_0/p^r)<A^\theta$.
For $f=\lfloor(j-r)/A\rfloor>0$ batch the $p^{j-Af}$ rows from the
remaining digits, padding the last batch. Transform those boundedly
many remaining digits directly. Transfers per entry satisfy
$T(j)\le C_\theta+uT(f)$ since the padding factor is at most
$1+W_0/p^r$. At $p^j\le c$ read and write once per entry. At bounded
$j$ direct gates also suffice. Enlarge $u$ within $(1,A^\theta)$ if
needed. Summing the recursion to this cutoff costs
$O_\theta((1+j/\log c)^\theta)$ per entry. Sign reversal and scaling
give the inverse in the same ring.

\paragraph{From columns to vertices.}
Divide a column program into sessions of $c$ transfers, with the last
possibly shorter. Each session is a local computation. Pass at most $c$
live store coordinates across each consecutive boundary. For an external
address forward each version from its writer or input terminal through
its successive reads, ending at the output terminal if required.
A new write starts a new version. Initial zeros are local. Contract each
access to its session and omit self-sends. Within a session a read after a
write is handled locally. Sends can be ordered by the original accesses
and the store boundaries.

There are $O_\theta(nP/c)$ sessions. Each is incident with at most $4c$
scalar sends, counting two store boundaries and two links per access.
Each terminal has at most two. Replicate each session $h=\lceil c/P\rceil$
times, assigning the $m$ columns to $h$ balanced groups consistently
throughout the program. A replica has volume
$O(c\lceil m/h\rceil)=O(nP)$ and support degree at most $4c$.
A terminal has volume $O(n)$ and degree at most $2h$.
Since $c\gtrsim P$ here, there are $O_\theta(n)$ replicas. Assign
them evenly to the $n$ actual vertices, which retain their terminal
roles. Padded terminals need no physical vertices. Keep each computation
separate and inline all self-sends. The bounds become $O_\theta(nP)$
on incident volume and $O_\theta(c)$ on degree.

\paragraph{Removing denominators.}
Use the integral cyclotomic basis of size at most two, so a ring symbol
uses at most two coordinates over $\mathbb Z[1/p]$. In causal order scale
each wire by a sufficiently large power of $p$ so that it is an integer
linear combination of the previously scaled coordinates and inputs.
Equalize output scalings to obtain $p^{a_p}$ times the transpose on
the free abelian group. The two scalings for $p=2,3$ are coprime, so a
local integer combination gives the transpose on every abelian group.
The union has support degree at most $D/128$ for all sufficiently large
$n$ in this range. Lemma~\ref{lem:distribute} gives the claimed peak.
Finitely many exceptions are handled by a path with larger constant.

\paragraph{Reduction to degree three.}
For the other range fix $1/2<\theta'<\theta$. We first construct a
degree-three graph of peak
$O_{\theta'}(n(\log n)^{\theta'}\log\log n)$ for sufficiently large $n$.
This step also follows from the bounded-degree result of
\cite[Section 10]{Nunley}. The following construction only needs
the large-degree case just proved.

Take $t=\lceil(\log n)^4\rceil$, $m=\lfloor n/(8t)\rfloor$, and form
$m$ groups of sizes between $8t$ and $16t$, padding the labels in
each group to $s=16t$ slots. Run the large-degree construction on $m$
groups with degree $t$ and exponent $\theta'$. Its peak is at most
$K=C_{\theta'}(m/t)(1+\log m/\log t)^{\theta'}$.
Use an independent copy for each of the $s^2$ ordered pairs of slots
$(a,b')$. Local demands within groups can also be handled separately.
To simulate one group, use $t$ positions. Assign the slots to positions,
at most 16 per position. Assign each incident group edge to a distinct
position. The calculation for $(a,b')$ is hosted at the position of $a$
throughout. A group send goes from this position to the assigned port,
crosses the group edge, and continues to the position of $a$ in the next
group. At most $s^2 K$ symbols cross any external edge. Within each group
this creates at most $32sK$ transmissions for each ordered pair of
positions, since each port handles a single edge. Inputs start at the position of $a$. After computation the
outputs must travel from that position to the position of $b'$.
This adds at most $16^2m$ sends per ordered pair of positions, including
within-group deliveries, since there are at most 16 slots at either end
and $m$ possible source groups. The total per ordered pair is $O(tK)$.

For clarity, arrange the positions on the graph of
$z\mapsto2z+u\bmod t$, $u=0,1$, ignoring loops and repetitions.
It has degree at most four. From each start all binary words of length
$\lceil\log t\rceil$ reach all positions, and using every word gives
each position fewer than $2t$ visits in any layer. Indeed each prefix
of length $j$ yields $2^j z+v$, $0\le v<2^j$, and these numbers
over all starts cover $[0,t2^j)$ once. Keep one path per ordered pair.
Route the internal transmissions along these paths. Since $s=16t$
and $m\le O(tK)$, the incident volume per position is
$O(t^2K\log t)$ including external traffic. Replace each position by a
path of at least eight actual vertices, distributing the group vertices
as evenly as possible. Give each of at most five incident links a
distinct path vertex. Assign the actual terminals to slots at their
positions, using the actual number of vertices there, at most 16.
Collect inputs and deliver outputs along the path, with computation
at one vertex. These local collections and deliveries cost $O(ms+s^2)$
per position. Degrees are now at most three and even a path edge sees
at most $O(t^2K\log t)$ traffic. This proves the degree-three estimate.

When $D\le(\log n)^2$, the loss $\log\log n$ and the factor
$(\log D)^\theta$ are absorbed by $(\log n)^{\theta-\theta'}$.
For $D\ge384$ apply Lemma~\ref{lem:distribute} to this degree-three
schedule. For bounded smaller degrees absorb $D$ in the constant.
The peak implies the asserted total volume by the edge count.
\end{proof}
\section{Peak load with a vertex budget}\label{sec:relays}

Let $M\ge n$ bound the \emph{total} number of vertices, including the $n$
terminals. We may design the simple graph subject to this budget and to
maximum degree at most $D$. Write $L$ for the maximum number of sends
on any edge, counting the two directions together. We take $b$ to be a
positive integer and count individual symbols. Put
\[
 T=2(n-1)b,\qquad K_0=\left\lceil T/D\right\rceil.
\]
For a class of protocols write $L^*(M)$ for the minimum peak and $M_0$
for the least total number of vertices at which $L=K_0$ is possible,
with $M_0=\infty$ if it is impossible.

\paragraph{Cuts.}
For a cut with $s$ terminals on one side the number of crossing uses
is at least $2s(n-s)b$, by evaluating the pencils at the cut indicator
minus its value at the reference vertex. This holds in the closure
because upper bounds on rank are closed. The same bound holds by direct
counting for routing. Singleton cuts and the edge count give
\begin{equation}\label{eq:relayport}
 L\ \ge\ \max\left\{\left\lceil \frac{T}{\min(D,M-1)}\right\rceil,
                    \frac{2W}{MD}\right\}.
\end{equation}

\subsection{Trading vertices for peak load}

For $3\le D\le n-1$ put $R=1+\log n/\log D$.
The following reduction separates its upper input from the volume
lower bound. It applies to linear exchange and to integral routing.
For the upper bound we only need to run disjoint copies, set unused
inputs to zero, and forward individual symbols.

\begin{theorem}[Vertex budget]\label{thm:relaybudget}
Suppose that $W\ge a n^2 b R^\sigma$ on all admissible graphs with
arbitrary relays. Suppose also that for each $N$ and $3\le d\le N-1$
there is a causal exchange on exactly $N$ terminals of degree at most $d$
with peak at most
\begin{equation}\label{eq:relayinput}
 A\,\frac{Nb}{d}\left(1+\frac{\log N}{\log d}\right)^\rho .
\end{equation}
Here $0<\sigma\le\rho$, $a>0$ and $A\ge2$. Then
\begin{align*}
 c\max\{1,n R^\sigma/M\}
 &\le \frac{D L^*(M)}{nb}
 \le C\max\{1,n R^\rho/M\},\\
 c n R^\sigma &\le M_0\le C n R^\rho .
\end{align*}
The upper constructions can simultaneously have $W\le C n^2 b R^\rho$.
The constants depend only on the displayed input constants and exponents.
The lower and upper implications may be used independently.
\end{theorem}

\begin{proof}
The lower estimates follow from \eqref{eq:relayport} and
$nb/D\le K_0\le3nb/D$.
For the construction fix $1\le g\le n$ and set
\[
 B=64\cdot 2^\rho A,\qquad
 K=\max\left\{ K_0,\left\lceil\frac{Bnb R^\rho}{Dg}\right\rceil\right\}.
\]
We will use at most $12ng$ vertices and peak at most $K$.
For $g=n$ we can use peak $K_0$ even if the second term is larger.
For $g<16$ with $g<n$ use \eqref{eq:relayinput} on the original terminals.

\paragraph{Copies of smaller exchanges.}
Partition the terminals into $g$ groups of sizes differing by at most
one. For each unordered pair of groups, including a group paired with
itself, take a separate network on their union. Its vertices are new
proxies. Each terminal owns one proxy for every partner group, hence
$ng$ proxies in total. For distinct groups exchange only the messages
between the groups by zeroing all other inputs. For equal groups
exchange all internal messages. A terminal first sends its inputs to
the appropriate proxies and finally collects the decoded outputs.
The core networks have order $t\le 2\lceil n/g\rceil\le4n/g$.
Each proxy has at most $2b\lceil n/g\rceil$ symbols to exchange with
its owner, counting both directions.

Use core degree $d=\max\{3,\lfloor D/2\rfloor\}$. If $t\le d+1$
use the complete graph, with edge load at most $2b\le K_0$.
Otherwise use \eqref{eq:relayinput}. Since $d\ge D/3$ and
$\log d\ge (\log D)/2$, every core edge has load at most $K$.
For $g=n$ each core is a singleton or a pair and has load at most $K_0$.

\paragraph{Attaching the terminals.}
For this step take $K=K_0$ if $g=n$.
At each terminal list its $T$ external symbols, with all traffic for
a given proxy contiguous, and cut the list into bins of size $K$
except possibly the last. At most $D$ bins are needed. The list only
assigns paths, so inputs can still travel before the core computations
and outputs afterwards.

Partition the terminals into batches of at most $\lfloor D/2\rfloor$,
filling all but the last batch. For each batch and each bin index used
in it, make one common relay. Join it to every terminal in the batch
using that bin. For each such terminal add one edge from the relay
towards its proxies in the bin. For a single proxy this edge goes
directly to the proxy. For $s\ge2$ proxies it goes to the root of a
new full binary tree with those $s$ proxies as leaves. Each tree edge
carries a subset of the bin. Distinct terminals own disjoint sets of
proxies, so a common relay never needs parallel edges. Its degree is at
most $2\lfloor D/2\rfloor$ and the number of common relays is at most
\[
 D\left\lceil n/\lfloor D/2\rfloor\right\rceil\le 4n .
\]
The $s-1$ new internal vertices of each tree can be charged to the
boundaries between proxy intervals strictly inside its bin. There are
at most $n(g-1)$ such vertices in all.

\paragraph{Degree at a proxy.}
For $g=n$ a proxy has at most two external edges because $2b\le K_0$,
and at most one core edge. Otherwise $g\ge16$. A proxy interval meets
at most
\[
 \left\lceil\frac{2b\lceil n/g\rceil}{K}\right\rceil+1
 \ \le\ \frac{2D}{15}+2
\]
bins, using $\lceil n/g\rceil\le 2n/g$ and $n\ge g\ge16$.
For $D\ge8$ this is at most $D/2$, so the core and the attachments
fit together.

For $3\le D\le7$ and $g<n$ each proxy has at most three core edges and at most
$D$ attachments. Its total incident volume is at most
\[
 (4A\,2^\rho+4)\frac{nb R^\rho}{g}\le K .
\]
Indeed the core contributes at most $Atb(2R)^\rho$ by
\eqref{eq:relayinput}, also valid for a clique by $A\ge2$.
Replace each proxy of degree $r$ by a path of $\max(1,r)$ vertices,
placing one former edge per position. Execute its computation at one
end and forward its traffic along the path. Each path edge sees at most
the former incident volume. The new degrees are at most three.
This uses at most $10ng$ vertices for the cores, including all path
replacements. Together with the terminals, trees and common relays
the count is at most $12ng$.

\paragraph{Choosing the number of groups.}
At $g_0=\min\{n,\lceil B R^\rho\rceil\}$ the peak is $K_0$.
If $M\ge12n$, use $g=\min\{g_0,\lfloor M/(12n)\rfloor\}$.
Unless already at $g_0$, this gives $g\ge M/(24n)$. For $M<12n$
use the input network on the $n$ terminals. This proves the two upper
estimates. For the simultaneous volume estimate multiply the peak
by at most $12ngD/2$ edges and use $g\le g_0\le 1+B R^\rho$.
\end{proof}

In particular, with Corollary~\ref{cor:goal} and Theorem~\ref{thm:cores} supplying the linear volume bound and input
\eqref{eq:relayinput} for every fixed $\rho>1/2$, the saturation
budget is $n R^{1/2+o(1)}$ as $R\to\infty$. The construction preserves
any common integer implementation of the input networks.

\subsection{Integral routing}

\begin{proposition}\label{prop:relayrouting}
For $3\le D\le n-1$ ordinary integral routing satisfies
\[
 \frac{D L^*_{\rm route}(M)}{nb}\asymp\max\{1,nR/M\},
 \qquad M_{0,{\rm route}}\asymp nR .
\]
\end{proposition}
\begin{proof}
The mean terminal distance is $\Omega(R)$ even with relays. For
$x=\log n/\log D\ge4$ a ball of radius $\lfloor x/2\rfloor$ has at
most $(3/2)\sqrt n\le n/2$ vertices. For $x<4$ use the distinct pairs.
Thus $W\gtrsim n^2bR$ even for fractional routing. To apply
Theorem~\ref{thm:relaybudget} we verify \eqref{eq:relayinput} with
$\rho=1$.

\paragraph{Routes on an arbitrary number of vertices.}
On $t\ge2$ vertices labelled modulo $t$ choose $k\ge2$ and put
$\ell=\lceil\log t/\log k\rceil$. Use $\ell-1$ radices equal to $k$
and a final radix $\lceil t/k^{\ell-1}\rceil$. Their product $m$
satisfies $t\le m<2t$. At a radix $a$, move from $z$ to
$az+u\pmod t$ for a digit $0\le u<a$. A self-step is local.
The undirected degree is at most $4k$, since each radix contributes
at most $a$ outgoing and $a$ incoming neighbours. From each start $z$
the complete words end at $mz+v\pmod t$ for $0\le v<m$, covering
every destination.

For a prefix with radix product $p$, the integers $pz+v$ with
$0\le z<t$ and $0\le v<p$ cover $[0,pt)$ exactly once. Thus each
vertex occurs $p$ times modulo $t$ and each occurrence extends to
$m/p$ words. Keeping one word per ordered pair gives incident volume
at most $2m\ell b$ at every vertex. Cycles may be erased.

\paragraph{Large degrees.}
For $d\ge1024$ set $t=N$ and $k=\lfloor d/512\rfloor$. Then
$\ell=O(1+\log N/\log d)$ and the support degree is at most $d/128$.
Write $U=2m\ell b$. Apply Lemma~\ref{lem:distribute} to this routing schedule,
which gives peak at most $\lceil128U/d\rceil$ and still uses only routing.

\paragraph{Bounded degrees.}
For $3\le d<1024$ and $N\ge8$, form $t=\lfloor N/4\rfloor$ groups of
sizes four through seven. Use the binary construction on the groups,
of degree at most four. Realize each group as a path on its own
vertices, assigning each incident intergroup edge to a distinct
position. The degree is at most three. Each ordered pair of distinct
groups requires at most $49b$ symbols. Within a group, each path edge
sees at most the group's incident volume plus $49b$ local traffic,
since every transit or nonlocal endpoint visit uses an intergroup
edge. This gives peak $O(Nb(1+\log N))$ and hence
\eqref{eq:relayinput} for bounded $d$. For $N<8$ use a path.
\end{proof}

\subsection{What terminal saturation forces}\label{sec:planeborder}

Consider for a moment arbitrary independent scalar demands between
terminals, with $d_{ij}=d_{ji}$ the total in both directions for a
distinct pair. Remove local demands. Call the terminals saturated if
each is incident with exactly $\sum_{j\ne i}d_{ij}$ wire uses.
Take components $C$ of the relay-induced graph, and let $w_{iC}$
count the uses from terminal $i$ to $C$ in both directions.
A direct terminal link can be treated as a separate component by
subdividing it once. This preserves a border comparison since the
two new pencil entries add to the old one, and preserves the count at
each terminal. For each component retain just its internal wires and
its links to terminals.

\begin{theorem}[Decomposition at saturated terminals]\label{thm:decompose}
For a border comparison with saturated terminals there are symmetric
nonnegative integers $c_{ijC}$ with
\begin{equation}\label{eq:relayallocation}
 \sum_{j\ne i}c_{ijC}=w_{iC},\qquad
 \sum_C c_{ijC}=d_{ij}.
\end{equation}
Split the original demands into these counts, keeping their directions.
Each component with its terminals has a border comparison for its
assigned demands using its own wires. In particular, if all components
are single relays, integral routing suffices on the original graph.
\end{theorem}

\begin{proof}
Let $\mathcal O=K[[t]]$, $F=K((t))$ and let $H=F^N$ index the $N$
nonlocal demands. We may assume $N>0$. Lemma~\ref{lem:chart} gives a
local system over $F$ with transfer $G=I+O(t)$. In the proof of
Lemma~\ref{lem:divergence} factor $x-G^{-1}y$ through the residuals
and substitute $y=Gx$. The external contributions at $i$ are
$S_i x$ and $-G^{-1}T_i y$. There is one signed matrix of rank at
most one per wire, with exact conservation at every relay. Add zero
matrices for unused wires. Group the signed contributions at terminal
$i$ from component $C$ into $M_{iC}$. Thus
\[
 P_i:=S_i-G^{-1}T_iG=\sum_C M_{iC},\qquad
 \sum_i M_{iC}=0,\qquad \operatorname{rank}M_{iC}\le w_{iC}.
\]
The middle identity follows by summing at the relays of $C$. Exact
conservation matters because individual matrix entries may have poles.

\paragraph{A direct sum over the Laurent field.}
Choose pairwise distinct scalars $a_i\in K$. Write
$P_*=\sum_i a_iP_i$ and $M_{*C}=\sum_i a_i M_{iC}$.
The matrix $P_*$ is invertible over $\mathcal O$ since its reduction is
diagonal with entries $a_i-a_j$ for demands $i\to j$.
For fixed $C$ let $V_C,V'_C$ be the sums of row and column spaces,
respectively, of all $M_{iC}$. Factoring each through its rank and
concatenating left factors horizontally and right factors vertically
gives a product equal to zero. Hence
\[
 \dim V_C+\dim V'_C\le\sum_i\operatorname{rank}M_{iC}
 \le\sum_i w_{iC}.
\]
The right sides sum to $2N$ by saturation. The row spaces together and
the column spaces together each span $H$ because $P_*=\sum_C M_{*C}$
is invertible. Consequently both families form direct sums.
The inequalities
$N\le\sum_C\operatorname{rank}M_{*C}\le\sum_C\dim V_C=N$
and their column counterparts show that each $M_{*C}$ has row space
$V_C$ and column space $V'_C$.

\paragraph{Operators with integral entries.}
Act on rows by $A_i=P_*^{-1}P_i$. For $v\in V_C$,
$v=\sum_B vP_*^{-1}M_{*B}$ is the direct sum decomposition.
Every term with $B\ne C$ vanishes. Since the columns of $M_{*B}$
span $V'_B$, we also have $vP_*^{-1}M_{iB}=0$ for all those $B$.
It follows that
\[
 vA_i=vP_*^{-1}M_{iC}\in V_C .
\]
The lattice $\Lambda_C=V_C\cap\mathcal O^N$ is saturated in a finite
free module over a discrete valuation ring, hence a direct summand.
It is invariant under the integral matrices $A_i$. Its reduction
$\overline V_C\subset K^N$ has dimension $\dim_F V_C$.

On the coordinates of an unordered pair $\{j,k\}$ the reduced operators
act as the scalars
$(\mathbf1_{i=j}-\mathbf1_{i=k})/(a_j-a_k)$, independent of direction.
Distinct pairs have distinct tuples of scalars, even in characteristic
two. Over the infinite field $K$ choose a linear combination separating
these finitely many tuples. Polynomial interpolation in this operator
gives the pair projections. Therefore $\overline V_C$ splits into
subspaces on individual pairs. Define $c_{jkC}$ to be their dimensions.

\paragraph{Multiplicities and component certificates.}
Although the reduced spaces need not a priori sum directly, the determinant
of $\sum_i z_i A_i$ for indeterminates $z_i$ is the product of the
determinants on the $V_C$ over $F$. Use lattice bases on each factor,
so both sides can be reduced. This gives the polynomial identity
\[
 \prod_{j<k}\left(\frac{z_j-z_k}{a_j-a_k}\right)^{d_{jk}}
 =
 \prod_{j<k}\left(\frac{z_j-z_k}{a_j-a_k}\right)^{\sum_C c_{jkC}}.
\]
Unique factorization gives the pair totals. The rank of the reduced
restriction of $A_i$ to $\overline V_C$ is
$\sum_{j\ne i} c_{ijC}\le\operatorname{rank}M_{iC}\le w_{iC}$.
Summing over $C$ gives equality by saturation, proving
\eqref{eq:relayallocation}.

For a fixed $C$ let $B_C$ have rows a lattice basis reducing to a basis
adapted to the pair subspaces, and choose a right inverse $J_C$ over
$\mathcal O$. Replace every signed wire matrix $U$ in that component by
$B_C P_*^{-1} U J_C$. This preserves the rank bounds and relay
conservation. At terminal $i$ the sum is
$B_C P_*^{-1} M_{iC}J_C=B_C A_i J_C$, the integral restriction matrix.
Upon reduction the resulting pencil is diagonal with entries
$(\lambda_j-\lambda_k)/(a_j-a_k)$ on the assigned pair spaces.
This is a border factorization by the same polynomial specialization
argument as in Lemma~\ref{lem:seed-growth}. Constant scalings give any
assigned directions. When $C$ is a single relay, simply route the
assigned symbols through it. Undo any subdivisions.
\end{proof}

\begin{corollary}[Saturation and finite planes]\label{thm:relayplane}
Suppose $3\le D<n-1$ and $D\mid 2(n-1)b$. Then $M_0\ge 2n$.
On exactly $2n$ vertices every border comparison attaining $K_0$
can be replaced by integral routing with the same peak on the same graph.
In particular $M_0=2n$ requires $n\le D(D-1)+1$. At $n=D(D-1)+1$,
\[
 M_0=2n\quad\Longleftrightarrow\quad
 \text{there is a projective plane of order }D-1 .
\]
\end{corollary}
\begin{proof}
At peak $K_0=T/D$ every terminal has degree $D$ and all its incident
edges are full. Two adjacent terminals would have a cut of capacity
at most $(2D-2)K_0<4(n-2)b$, since $K_0>2b$. Thus all $nD$ terminal
incidences go to relays. This requires at least $n$ relays. At equality
every relay has $D$ terminal neighbours and no relay neighbours.
Apply Theorem~\ref{thm:decompose}. Every pair has a common relay, so
$\binom n2\le n\binom D2$. When $n=D(D-1)+1$ equality forces every
pair to occur exactly once. Two relays then meet at most once and the
dual count shows they meet exactly once. Terminals as points and
relays as lines give the required plane. Conversely its incidence graph
routes every pair through its unique line, loading each incidence by
$2b(D-1)=K_0$.
\end{proof}

For example the one- and two-dimensional subspaces of $\mathbb F_p^3$
for a prime $p$ give the points and lines of a plane by containment.
Thus for $D=3,n=7$ the exact budget is $14$ for every $b$.

More generally put $s=1+\lceil(n-1)/D\rceil$. Each active component
touches at least $s$ terminals by \eqref{eq:relayallocation}, since
each attachment carries $K_0$ and any pair contributes at most $2b$.
A component of $v$ vertices has at most $(D-2)v+2$ attachments by
connectivity. There are at most $\lfloor nD/s\rfloor$ active components,
so under the divisibility hypothesis
\[
 M_0\ge n+\left\lceil\frac{nD-2\lfloor nD/s\rfloor}{D-2}\right\rceil.
\]

\subsection{Saturated terminals over finite alphabets}\label{sec:nonlinear}

Nunley \cite[Theorem~1]{TwoStage} obtains fractional routing within
directed link budgets for arbitrary exact nonlinear codes in two stages
without a saturation hypothesis. Here we allow any number of interactive
steps, assume terminal saturation, and count both directions together.
In fact the following argument uses only finite sets.

A wire is now a shared variable over a common alphabet of size $Q\ge2$.
Each vertex imposes an arbitrary relation on the incident variables and
its own source and proposed output symbols. A global assignment of all
external symbols must extend to the wires exactly when every proposed
output equals the corresponding input. This includes any deterministic
fixed causal schedule correct on every input, by imposing its local
functions as relations. Internal witnesses may be nonunique.

\begin{theorem}[Exact relations]\label{thm:nonlinear}
For saturated terminals with such relations there are positive integers
$m_{ijC}=m_{jiC}$ satisfying
\begin{equation}\label{eq:cardallocation}
 \prod_{j\ne i}m_{ijC}=Q^{w_{iC}},\qquad
 \prod_C m_{ijC}=Q^{d_{ij}} .
\end{equation}
Consequently \eqref{eq:relayallocation} has a fractional solution,
and an integral one if some prime divides $Q$ to the first power.
For single-relay components these give fractional and, respectively,
integral routing on the same graph.
\end{theorem}
\begin{proof}
Subdivide direct links by equality constraints, and fix any local demands.
Let $X_a$ be the $d_{ij}$ symbols for the unordered pair $a=\{i,j\}$.
Write $Y_{iC}$ for all shared symbols between $i$ and $C$,
$Y_i=(Y_{iC})_C$ and $Y_C=(Y_{iC})_i$.

\paragraph{Gluing local assignments.}
If two satisfying assignments agree on all wires of a cut, we may combine
one side of the first with the other side of the second. Exactness forces
all demands crossing the cut to agree in the two assignments. This proves
the cut bound by counting strings. In particular $Y_i$ determines
$(X_a)_{a\ni i}$. All values of this tuple occur, and by saturation the
two alphabets have the same size. Thus the correspondence is bijective
and every $Y_i$ occurs.

Let $\mathcal R_C$ be the set of values of $Y_C$ allowed by the relay
relations in $C$. The set of feasible boundary arrays is exactly
$\prod_C\mathcal R_C$. Indeed arbitrary choices in these factors can be
combined with the terminal data belonging to the resulting $Y_i$.
There is no further constraint on joining them, since inputs and
proposed outputs are separate variables. Exactness then enforces their
agreement on each demand.

\paragraph{Recovering the pair labels.}
For $a=\{i,j\}$ the bipartite graph of possible $(Y_i,Y_j)$ is a
disjoint union of complete bipartite graphs indexed by $X_a$. Two
assignments of incident demands agreeing on that pair extend to one
full input. Conversely agreement is necessary. By the product description,
a pair of strings is an edge exactly when for every $C$ its projection
is an edge of the graph of allowed $(Y_{iC},Y_{jC})$.

Each factor graph has the same disjoint complete bipartite structure.
Indeed in a rectangle of two left and two right vertices, three edges
force the fourth. This property descends to the factor by fixing any
one edge in each other factor. It implies the stated structure by
shortening paths, and there are no isolated vertices. Hence the label
$X_a$ is in bijection with the tuple of component labels of these
factor graphs. Let their respective numbers be $m_{ijC}$. This proves
the second product of \eqref{eq:cardallocation}.

At terminal $i$ the bijection from $Y_i$ to all incident $X_a$ now
becomes a bijection to all their factor labels. It is a product of
maps, each using only $Y_{iC}$, because the label of a complete bipartite
component is known at either endpoint. Every factor map is therefore
bijective. This proves the first product. Take
$c_{ijC}=v_p(m_{ijC})/v_p(Q)$ for any prime $p\mid Q$, where $v_p$
denotes the prime exponent. For single relays route these amounts,
retaining the prescribed directions. Undo any subdivisions.
\end{proof}

The cut and pair-count arguments of Corollary~\ref{thm:relayplane}
now give the same finite-plane equivalence for exact relations over
every finite alphabet. At $n=D(D-1)+1$ every pair then has a unique
common relay, so integral routing suffices regardless of alphabet size.
This argument makes no general nonlinear volume claim.

\subsection{Exact answers at the ends of the degree range}

\begin{proposition}\label{prop:relaylarge}
For $D\ge n-1$ and every $M\ge n$ the common optimal peak for linear
exchange and integral routing is
\[
 L^*(M)=\left\lceil \frac{T}{\min(D,M-1)}\right\rceil,
 \qquad M_0=1+\left\lceil T/K_0\right\rceil .
\]
\end{proposition}
\begin{proof}
Set $d=\min(D,M-1)$ and $K=\lceil T/d\rceil\le2b$.
Use the terminal clique and $h=d-n+1$ further vertices each joined
to every terminal. Between each pair deliver $K$ of the $2b$ symbols
directly. It remains to route $2b-K$ copies of the complete graph,
where edges retain their prescribed directions for delivery but can
be grouped without regard to orientation. The residual degree is
$u=(n-1)(2b-K)\le hK$. If $u=0$ we are done.

For even $n$ each complete graph splits into perfect matchings.
On labels $\infty$ and the residues modulo $n-1$, pair $\infty$ with
$j$ and $j+i$ with $j-i$ for $1\le i\le(n-2)/2$, once for each $j$.
Distribute the $u$ matchings among the $h$ relays, at most $K$ per
relay, and send each matched symbol via its assigned relay.

For odd $n=2m+1$ each complete graph splits into Hamilton cycles.
On $\infty$ and the residues modulo $2m$ take the cycles
\[
 (\infty,j,j-1,j+1,j-2,j+2,\ldots,j-(m-1),j+(m-1),j-m,\infty)
\]
for $0\le j<m$, using the paired offsets only for $1\le i<m$.
The finite edges exhaust the distinct unordered pairs of sums
$2j-1$ and $2j$ modulo $2m$, and the edges at $\infty$ are disjoint.
Assign as many of the $u/2$ cycles as possible to single relays,
at most $\lfloor K/2\rfloor$ cycles per relay. If any remain,
$K$ is odd, all relays have one slot per terminal left, and at most
$\lfloor h/2\rfloor$ cycles remain. For each such cycle use a disjoint
pair of relays. Delete one cycle edge and route the remaining path
alternately through the two relays. Its length is even, so its endpoints
have spare slots at opposite relays. Route the deleted edge via both
relays, adding an edge between them. This extra edge carries one
symbol and is allowed since $h\ge2$ implies $d\ge n+1$.
All capacity and degree bounds follow. Equation~\eqref{eq:relayport}
proves optimality and gives the stated $M_0$ since $K_0\le2b$.
\end{proof}

For completeness, when $D=2$ and $n\ge3$ the exact peak for either
model is $\lfloor n/2\rfloor\lceil n/2\rceil b$ for all $M\ge n$.
In a path or cycle containing all terminals, cut off a consecutive
segment containing $\lfloor n/2\rfloor$ of them. At most two edges
cross, giving the lower bound by the total cut inequality.
On the terminal cycle route by shortest paths, taking the clockwise
path for each ordered antipodal demand in the even case. All edges
then have equal load, giving the formula by summing distances.
Thus $M_0=\infty$ when $D=2$ and $n\ge4$. Degree one allows exchange
only for $n=2$.
\section{Independent demands of unequal frequencies}\label{sec:skew}

A highly nonuniform product law can force more communication than a
square root of its entropy would suggest. We quantify this effect when
designing the graph with arbitrary relays. Let $\pi=(\pi_i)_{i=1}^n$ be
a positive probability vector, $n\ge2$. Require $N\pi_i\pi_j$ independent
symbols from $i$ to $j$, assuming integral counts. Local deliveries are
free. For a maximum degree bound $D\ge3$ put
\[
 h_i=-\log\pi_i,\qquad H=\sum_i\pi_i h_i,\qquad
 G=\sum_{i,j}\pi_i\pi_j|h_i-h_j|,\qquad R=1+\frac{H}{\log D}.
\]
Write $q_{\rm lin}$ and $q_{\rm rout}$ for the minimum total volume
divided by $N$, over simple graphs and, respectively, linear protocols
over a fixed field and ordinary routing.

\begin{theorem}[Product demands]\label{thm:skew}
If $\max_i\pi_i\le 1/2$, then for each fixed $\theta>1/2$,
\[
 \sqrt R+\frac{G}{\log D}
 \ \lesssim\ q_{\rm lin}\
 \lesssim_\theta R^\theta+\frac{G}{\log D},
 \qquad q_{\rm rout}\asymp R .
\]
If one terminal has mass $1-\varepsilon>1/2$, let $\sigma$ be the
conditional law on the remaining terminals. Then
\[
 q_{\rm lin}\asymp q_{\rm rout}
 \asymp \varepsilon\left(1+\frac{H(\sigma)}{\log D}\right).
\]
The lower bounds for linear protocols hold even for the border comparison.
The coding upper bounds use causal integer operations and work over
every abelian group.
\end{theorem}

\begin{proof}
\emph{Distances and cuts.}
Every terminal pair is connected in the support carrying the demands.
For a placement of the vertices on the real line by a function $f$,
the cut count underlying \eqref{eq:relayport} gives
\begin{equation}\label{eq:skew-coarea}
 N\sum_{i,j}\pi_i\pi_j|f(i)-f(j)|
 \ \le\ \sum_{uv\in\mathcal W}|f(u)-f(v)|.
\end{equation}
Indeed, specializing the pencil variables to the indicator of a cut
(subtracting its value at the reference vertex) makes each diagonal
rank count the separated pairs with multiplicity. Rank cannot increase
under constant multipliers or in the closure of rank-bounded matrices.
Integrate this cut inequality over the level sets of $f$. Components
without terminals can be ignored.

Let $d$ be graph distance and $a=\log(2D)$. For any vertex $v$,
$\sum_{u\ne v}2^{-a d(u,v)}\le\sum_{r\ge1}D^r(2D)^{-r}=1$.
Consequently a probability law $\sigma$ away from $v$ has
$H(\sigma)\le a\sum_i\sigma_i d(v,i)$, by the entropy bound for
lengths satisfying Kraft's inequality. With possible mass at $v$
add one bit to the right. Conversely, a root with a separate leaf
for each symbol of a probability law $\sigma$ can be given a tree of
maximum degree $D$ and mean leaf depth at most
$1+H(\sigma)/\log(D-1)$. Use a prefix code over $D-1$ letters with
lengths $\max\{1,\lceil-\log\sigma_i/\log(D-1)\rceil\}$.

In the heavy-terminal case take $f$ to be distance to that terminal.
The left side of \eqref{eq:skew-coarea} includes the heavy-to-light
and light-to-heavy terms totaling at least $N\varepsilon$ times the
mean light depth. The depth is at least one and at least
$H(\sigma)/a$. A tree rooted at the heavy terminal, with light leaves
as above, routes all pairs at normalized cost at most twice
$\varepsilon$ times its mean light depth.

Assume now $\max_i\pi_i\le1/2$. Summing singleton cuts gives
$q=W/N\ge 1-\sum_i\pi_i^2\ge1/2$. Routing pays at least the mean
distance, so the same entropy bound at each possible start implies
$q_{\rm rout}\gtrsim R$. A prefix tree on all terminals with a new root
gives the reverse inequality.

\emph{The cost of variation in the masses.}
Use the $a$-Lipschitz function
\[
 f(v)=\min_i\{h_i+a\,d(v,i)\}.
\]
At each terminal $j$ we have $f(j)\le h_j$. If $h_j-f(j)>s\ge0$,
some $i$ satisfies $\pi_j<2^{-s}\pi_i2^{-a d(i,j)}$. By summing over
$i$ and $j$, the $\pi$-mass of these terminals is at most $2^{1-s}$.
Thus $\sum_j\pi_j(h_j-f(j))=O(1)$ and
\eqref{eq:skew-coarea} implies $G\le aq+O(1)$.

Order the terminal masses decreasingly, and let $j$ denote the resulting
index. The rank bound \eqref{eq:port-uneven} implies
$\sum_j\pi_j\sqrt{\log j}\lesssim q\sqrt{\log D}$.
Moreover
\[
 \Pr_{j\sim\pi}\{h_j>2\log j+s\}
 \le 2^{-s}\sum_{j\ge1} j^{-2}.
\]
Integrating the tail of the square root of the positive excess gives
$\sum_j\pi_j\sqrt{h_j}\lesssim 1+q\sqrt{\log D}$.
As $\sum_j\pi_j|h_j-H|\le G$, we have
$\sqrt H\le \sum_j\pi_j\sqrt{h_j}+\sqrt G$.
Together with $q\ge 1/2$, these estimates prove both terms of the
coding lower bound.

\emph{Construction by probability classes.}
It suffices to consider $1/2<\theta<1$. Partition the terminals by
$k=\lfloor h_i\rfloor$. Write $m_k$ for the size of a nonempty class
and $p_k$ for its mass. We first construct disjoint coding networks
with a separate proxy vertex for each terminal participating in each
network. A proxy needs one spare edge to connect to its owner.

On $m\ge2$ vertices and for integer width $b$ we may run a full exchange
with total volume
\[
 O_\theta\left(m^2 b(1+\log m/\log D)^\theta\right)
\]
and supply one attachment per vertex, allowing auxiliary vertices.
For $D\ge4$ use Theorem~\ref{thm:cores} with degree $D-1$ if $m>D$,
and use direct sends on a complete graph otherwise. For $D=3$ use the
degree-three bound when $m\ge4$ and direct sends otherwise. To free a
port at a vertex of degree three, replace it by two adjacent vertices.
The first hosts its computation, one former edge and the attachment,
and the second forwards the other two edges' traffic. Each old send
takes at most three hops even if both ends split.

For a pair of distinct classes of sizes $s\le t$, partition the larger
into $r=\lceil t/s\rceil$ groups of size at most $s$. For each group
run an exchange on $2s$ vertices, with $s$ proxies for the smaller class
and $s$ positions for the group, including dummies if needed. Keep
only the demands between the two sides. For a class paired with itself
use one network of its own size, skipping singleton classes in this step.
In each case use as $b$ the largest nonlocal multiplicity for the
class pair, padding all other inputs with zeros. Within that class pair
multiplicities differ by a factor at most four. Since $rs\le 2t$ and
$m^2\le2m(m-1)$ for $m\ge2$, the padded number of scalar positions is
at most a constant times the number of genuine nonlocal demands.
The logarithm of the network order for a pair from classes $k,l$ is
at most $2+k$, since $m_k\le2^{k+1}$ and the order is at most $2m_k$.
Charging each ordered class pair its share of these costs, the total
normalized core volume is at most
\[
 C_\theta\sum_k p_k\left(1+\frac{k+2}{\log D}\right)^\theta
 \ \lesssim_\theta R^\theta
\]
by concavity and $\sum_k k p_k\le H$.

\emph{Attaching the proxies.}
Give each terminal in class $k$ a private prefix tree rooted there,
first coding the partner class $l$ using probabilities $p_l$. If it
has multiple proxies for this partner, append a fixed-length code
for the group index over $D-1$ letters. Use the proxies as the leaves,
discarding unused words. All trees have degree at most $D$, and every
proxy is used as a leaf only once. Deliver original inputs to the
proxies before the exchanges and return the outputs afterwards.
The normalized cost of these paths is bounded by a constant times
\[
 1+\frac{H(p)+\sum_{k,l}p_kp_l|\log m_k-\log m_l|}{\log D}.
\]
Indeed each endpoint pays for one partner class and at most
$\lceil\log r/\log(D-1)\rceil$ extra letters, with
$\log r\le1+|\log m_k-\log m_l|$.

For independent $K_1,K_2$ of law $p$, we have
$\mathbb E|K_1-K_2|\le G+1$. Fix a value $k_0$ of the second index
with $\mathbb E|K_1-k_0|\le G+1$. A sign bit and a unary code for
the absolute difference give $H(p)\le G+3$. Finally
$k+\log p_k\le\log m_k\le k+1+\log p_k$, so the remaining mean
difference is at most $G+2+2H(p)$. This proves the upper bound with
all attachments included.
\end{proof}
\clearpage
\section*{Proof dependencies and verification}
The uniform lower bound uses only Sections~2--6. Its chain of
implications is shown below. The last three rows concern the additional
results on network design and on unequal demands.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.208\linewidth}>{\raggedright\arraybackslash}p{.42\linewidth}>{\raggedright\arraybackslash}p{.30\linewidth}@{}}
\toprule
Claim & Main inputs & Conclusion\\
\midrule
Theorem~\ref{thm:seed}
 & Spectral plane and character-table rectangle \cite{FFT}, fixed-degree argument \cite{WW,Nunley}
 & Suitable spaces over every characteristic\\[3pt]
Proposition~\ref{prop:border}
 & Lemmas~\ref{lem:chart} and~\ref{lem:cut}, bounded rank of the two clipping errors
 & Cuts that survive degeneration\\[3pt]
Theorem~\ref{thm:main}
 & \eqref{eq:bounded}, Theorem~\ref{thm:pair} from \cite{Entropy}, Lemma~\ref{lem:optim}
 & Truncated local charges, including relays\\[3pt]
Theorems~\ref{thm:cores}, \ref{thm:relaybudget}
 & Fixed prime recursion \cite{FFT}, integer conversion \cite{Nunley}, proxy networks
 & Peak with a vertex budget\\[3pt]
Theorem~\ref{thm:decompose}
 & Lemmas~\ref{lem:chart}, \ref{lem:divergence}, rank equalities and a determinant
 & Component allocation independent of spectral theory\\[3pt]
Theorem~\ref{thm:skew}
 & \eqref{eq:first}, \eqref{eq:port-uneven}, cuts, Theorem~\ref{thm:cores}
 & Product laws with unequal masses\\
\bottomrule
\end{tabular}
\end{center}

The numerical constants in the spectral comparison are included to fix
the scope of the external input. They do not yield a useful numerical
value for the absolute constant in Theorem~\ref{thm:main}. The finite
tests accompanying this draft cover rational flag calculations, delay
matrices, truncated Laurent products, routing, and grouping of unequal
demands. They do not certify an infinite family, the cited spectral
or entropy theorems, or the existence of the Fourier templates.

\end{document}